%% file: analytic_disk.tex
\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=153mm,textheight=235mm,centering,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,enumitem}
\usepackage{xcolor}
\definecolor{linkink}{RGB}{24,61,82}
\usepackage[colorlinks=true,allcolors=linkink,bookmarksnumbered=true,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Analytic disc maps near the identity and loss of finite-time expansion},
  pdfauthor={Lu Yuhan},
  pdfdisplaydoctitle=true
}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Analytic disc maps near the identity]{Analytic disc maps near the identity\\
  and loss of finite-time expansion}
\author{Lu Yuhan}
\email{2629216114@qq.com}
\date{}

\makeatletter
\renewcommand{\@setauthors}{%
  \par\medskip
  \begingroup\centering
    \normalfont\normalsize\authors\par
    \nobreak\smallskip
    \small\href{mailto:2629216114@qq.com}{\textnormal{2629216114@qq.com}}\par
  \endgroup}
\let\addresses\@empty
\makeatother

\begin{document}
\begin{abstract}
Fix \(\rho>0\) and \(0<\alpha\le1\). For every sufficiently
small \(\varepsilon>0\) we construct a real analytic area-preserving
diffeomorphism of the closed unit disc with metric entropy at least
\(\exp(-C_{\rho,\alpha}\varepsilon^{-1-\alpha})\) for normalised
area. The map fixes the boundary pointwise. It and its inverse
extend holomorphically to the complex \(\rho\)-neighbourhood of the
disc, where their supremum distances to the identity sum to less
than \(\varepsilon\).
A return tower supplies finite-time expansion. By telescoping
over successive doublings of time, we express the integral of the
largest Lyapunov exponent on the tower in terms of this expansion
and the losses incurred when adjacent time intervals are joined.
We bound the expected area of large losses at each scale using
a single Gaussian perturbation fixed throughout the orbit.
\end{abstract}
\maketitle
\markboth{Analytic disc maps near the identity}{Loss of finite-time expansion}

\section{Introduction}

Can an analytic area-preserving diffeomorphism of the disc have
positive metric entropy arbitrarily close to the identity?
We prove a quantitative lower bound on the entropy with the
complex neighbourhood fixed in advance.

Katok \cite{Kat79} constructed smooth area-preserving Bernoulli
diffeomorphisms of surfaces. On the two-torus, Przytycki
\cite{Prz82} obtained an elliptic island and an invariant region
of positive metric entropy for the same smooth map. Berger
\cite[Theorem~A]{Ber23} established such coexistence for analytic
symplectomorphisms on closed surfaces. For perturbations of the
identity on the disc, Berger and Turaev \cite{BT19} settled the
smooth problem posed by Herman \cite[Conjecture~4.2, p.~800]{Her98}.

Let \(\mathbb D\) be the closed unit disc in \(\mathbb R^2\) and
\(\nu=dz/\pi\) its normalised area. Write
\(U_\rho=\{z\in\mathbb C^2\mid {\rm dist}(z,\mathbb D)<\rho\}\),
where \({\rm dist}\) is Euclidean. We write
\(\|\cdot\|_{U_\rho}\) for the supremum norm.

\begin{theorem}[Entropy at fixed complex width]\label{thm:main}
Fix \(\rho>0\) and \(0<\alpha\le1\). There exist constants
\(C_{\rho,\alpha}>0\) and \(\varepsilon_0(\rho,\alpha)>0\) such
that for every \(0<\varepsilon<\varepsilon_0(\rho,\alpha)\)
there is a real analytic area-preserving diffeomorphism \(F\)
of \(\mathbb D\) fixing its boundary pointwise.
Both \(F\) and \(F^{-1}\) extend holomorphically to \(U_\rho\), and
\begin{equation}\label{b:main}
\begin{split}
 \|F-{\rm id}\|_{U_\rho}+\|F^{-1}-{\rm id}\|_{U_\rho}
       &<\varepsilon,\\
 h_\nu(F)&\ge \exp(-C_{\rho,\alpha}\varepsilon^{-1-\alpha}).
\end{split}
\end{equation}
\end{theorem}

Theorem~\ref{thm:main} addresses \cite[Conjecture~1.1]{Ber23}
and \cite[Problem~2.16]{Ber26}. In \cite[Conjecture~1.2]{Ber23},
Berger asks whether, on every closed analytic symplectic surface,
each analytic symplectomorphism with an elliptic periodic point
admits analytic symplectic perturbations of positive metric entropy.
This broader question lies outside the scope of the theorem.

The extensions need not map \(U_\rho\) into itself. The constants
need not be uniform as \(\alpha\) tends to zero. Taking \(\alpha=1\)
suffices for the existence question at every fixed width.

\subsection{What the finite return supplies}
We use a time step \(\tau\asymp_\rho\varepsilon\) along a
Hamiltonian homoclinic loop. In rescaled coordinates, one passage
near the saddle and around the loop produces a nonlinear transverse
distortion followed by a quarter turn and then a shear, as in
\eqref{b:shear}. We cancel this error to a fixed
high order by realising each desired factor over several passages.
The resulting return after \(p\) iterates approximates a fixed
smooth map with an expanding island \(I\). The comparison in
\eqref{b:return} takes place in rescaled real coordinates, whose
area factor in the original disc is \(J\).

The construction works for every field in a specified ball of
analytic perturbations. An invariant curve for the return gives
a base \(E\) with \(F^p E=E\) and a disjoint tower
\(\mathcal T=\bigcup_{i=0}^{p-1} F^i E\). At a large multiple
\(T\) of \(p\), the integrated expansion on \(E\) admits matching
upper and lower estimates, derived in \eqref{b:launch}.
All times below count iterates of \(F\), including the intermediate
steps of the return.

\subsection{Which losses matter}
For the standard map at large parameters, OpenAI~\cite{OA26} and
Slijep\v{c}evi\'c~\cite[Section~1.1, (1.6)]{Sl26} track the mean shortfall
in derivative growth relative to a one-step upper bound. We likewise
measure cancellation at the midpoint as the time
interval doubles. Here the initial expansion comes from a return
tower, and we sum the large losses on its base.

Write \(D_Q(z)\) for the sum of the logarithmic derivative norms
on two consecutive intervals of length \(Q\) minus the logarithmic
norm on their union. Let
\[
 Z_E=\sum_{j\ge0,\ Q=2^jT}\frac{1}{2Q}
       \int_E D_Q(z)\,{\bf1}_{\{D_Q(z)\ge Q^{0.99}\}}\,dz .
\]
For every accepted field and every such base the balance
\eqref{b:identity} reads
\[
 \frac1J\int_{\mathcal T}\lambda_+(F,z)\,dz+\frac pJ Z_E
    = |I|\log(9+4\sqrt5)+O(\tau^{31/16}),
\]
where \(\lambda_+\) is the largest Lyapunov exponent per iterate
of \(F\). This balance alone allows all the expansion to
disappear. To retain a positive amount it suffices that \(p Z_E/J\)
fall short of the leading term by a fixed positive amount.

We estimate these losses before choosing an enclosing curve.
Every tower lies in the measurable invariant set
\(K_F=\bigcap_{j\in\mathbb Z} F^{-j}\overline B(0,1/2)\).
The weight in the generating function vanishes to second order
at the boundary of the disc and is bounded below in the mixed
coordinates of \(K_F\). This permits the stronger interior estimate
in \eqref{w:deep}. We draw the field once and sum the expected
losses on \(K_F\) over all dyadic times under the same conditional
law. We can then select a field and take any of its enclosing
curves.

Section~\ref{sec:window} proves the whole-window estimate
(Theorem~\ref{thm:window}) independently of the return construction.
In Sections~\ref{sec:returns}--\ref{b:balance} we construct the
return, derive the balance and apply the estimate to prove
\eqref{b:main}. Appendix~\ref{sec:counter} shows that the estimate
can fail if the lower bound on the noise amplitude is dropped.

\input{windows}
\input{returns}
\appendix
\input{example}

\end{document}

%% file: windows.tex
\section{Cancellation over a whole window}\label{sec:window}

Write \(z_j=F^jz_0\), and use the Euclidean operator norm to put
\[
 X(i,j)=\log\|DF^{j-i}(z_i)\|,\qquad
 D(i,t,j)=X(i,t)+X(t,j)-X(i,j).
\]
We also write \(D_Q=D(0,Q,2Q)\). For an area-preserving map of
the plane the norm of a derivative matrix equals that of its inverse.
Consequently
\begin{equation}\label{w:loss}
 0\le D(i,t,j)\le 2\min\{X(i,t),X(t,j)\}.
\end{equation}
Large loss requires two large factors. It also requires a close
alignment at their junction. The difficulty in using the latter
condition is that the same random function determines both factors
and the orbit at which we evaluate them.

\subsection{The family and the estimate}
For an integer \(Q\) consider
\[
 F=S_W\circ P_0,\qquad W=W_0+\omega\Phi,\qquad
 \Phi=\lambda\sum_\mu \nu_\mu \xi_\mu e_\mu .
\]
Here \(P_0\) is a deterministic area-preserving diffeomorphism,
\(W_0,\omega\) are deterministic real analytic functions and the
\(\xi_\mu\) are independent standard real Gaussians. A single draw
gives the map for the entire orbit. The generating map is defined by
\begin{equation}\label{w:gen}
 S_W(u,v)=(U,P),\qquad v=P+W_u(u,P),\qquad U=u+W_P(u,P).
\end{equation}
For a physical output \(z=(U,P)\) let \(y_F(z)=(u,P)\) denote the
corresponding mixed coordinates. Differentiation of \eqref{w:gen}
gives \(\det DS_W=1\).

Use a fixed large period, with fundamental frequency \(\sigma\).
The real Fourier basis consists of the constant and a sine and cosine
for each pair of opposite nonzero frequencies. At frequency
\(\sigma m\), \(m\in\mathbb Z^2\), either basis function has order
\(|\mu|_1=|m_1|+|m_2|\). For \(\omega\equiv1\)
one can omit the constant. Assume that \(\lambda,\nu_\mu>0\) and
\begin{equation}\label{w:spectrum}
 \max_{|\mu|_1\le N}\log^+(1/\nu_\mu)\le C(1+N)\log(2+N),
 \qquad \log^+(1/\lambda)\le C Q^{0.90}.
\end{equation}
We assume almost sure locally uniform convergence of the series and
the derivatives used below on their domains, giving a measurable
analytic field. We impose the following uniform hypotheses.

\smallskip
\noindent\emph{Acceptance.}
A symmetric convex norm ball \(\mathcal A\) of fields has probability
at least \(1/2\). It contains every field produced by a unit vector
in the standard Gaussian coordinates, including the factors
\(\lambda\nu_\mu\). We use Borel balls \(\mathcal A,2\mathcal A\).
For every field in \(2\mathcal A\) the real forward and inverse
equations in \eqref{w:gen} have unique solutions on the domains
in use, and each entry of \(D^2W\) has modulus at most \(1/8\).
The following geometric and area hypotheses concern accepted fields
\(\Phi\in\mathcal A\) only.

\smallskip
\noindent\emph{Geometry.}
There is an invariant set \(E_F\), jointly measurable in the field
and the point. These sets and their orbits lie in a fixed bounded
real region. On the fixed coordinate domains in use the changes
between physical and mixed coordinates and the change
\[
 x(y)=(\sin(\sigma u),\sin(\sigma P))
\]
are uniformly bi-Lipschitz, with a single branch of the inverse.
Write \(x_F=x\circ y_F\) and \(x_j=x_F(z_j)\). All \(x_j\) for
\(z_0\in E_F\) lie a fixed positive distance inside a closed square
\(B_x\) in this chart. For \(L=Q^{C_1}\ge2\), with \(C_1>0\) fixed,
\begin{equation}\label{w:lip}
 L^{-1}|z-z'|\le |G(z)-G(z')|\le L|z-z'|
\end{equation}
holds for \(F\) on the real region in use and for
\(\mathcal F=x_F\circ F\circ x_F^{-1}\) on \emph{all} of \(B_x\).
At each physical orbit point for \(F\), and at every real centre
in \(B_x\) for \(\mathcal F\), the respective map extends
holomorphically to a polydisc of radius \(L^{-1}\), with both
the map and its first derivative bounded by~\(L\).

\smallskip
\noindent\emph{Small weights.}
With \(|\cdot|\) denoting planar area for sets, assume
\begin{equation}\label{w:S1}
 \big|\{z\in E_F\mid |\omega(y_F(z))|<e^{-Q^{0.05}}\}\big|
       \le C e^{-cQ^{0.05}}.
\end{equation}

\begin{theorem}[Whole-window estimate]\label{thm:window}
Under the preceding hypotheses, for all sufficiently large \(Q\),
\begin{equation}\label{w:S3}
\begin{split}
 &\mathbb E_{\mathcal A}
   \big|\{z_0\in E_F\mid D_Q\ge Q^{0.99}\}\big|\\
 &\qquad\le C Q e^{-cQ^{0.05}}+C e^{-cQ^{0.91}}+C e^{-Q^{0.99}/8}.
\end{split}
\end{equation}
Here \(\mathbb E_{\mathcal A}\) conditions once on acceptance.
The first term can be omitted if the set in \eqref{w:S1} is empty.
The data may vary with \(Q\), with constants and the lower threshold
for \(Q\) depending only on the uniform hypotheses.
\end{theorem}

For example, for the weight
\(\omega(y)=(1-|y|^2)^2e^{-|y|^2}\) on a bounded region,
the small-weight set in mixed coordinates lies within
\(O(e^{-Q^{0.05}/2})\) of the unit circle. The change of coordinates
gives \eqref{w:S1}. A source whose mixed image stays uniformly
inside that circle incurs no such loss. Appendix~\ref{sec:counter}
examines the amplitude condition in \eqref{w:spectrum}.

\smallskip
\noindent\emph{Proof of Theorem~\ref{thm:window}.}
We first keep an orbit fixed and vary a second derivative at a
specified time. The cost of this variation depends on the
geometry of the entire orbit. A second
change of variables bounds the cost incurred by very close visits.
If the variation is still expensive throughout an expanding segment,
then its points have many close copies or lie near a short list of
algebraic curves. Both alternatives give a cover by few thin orbit
tubes. We finish by integrating the actual derivative on each tube.

\subsection{A change of variables with the orbit fixed}
Put \(q=2Q\). We discard windows with any of the \(q\) outputs
violating the weight bound. By invariance and area preservation the
cost for each map is at most the first term of \eqref{w:S3}.

For \(0\le i<j\le q\) fix \(z_i\) and write \(p=j-i\).
Let \(\mathcal H\) be the Euclidean space of standard Gaussian
coordinates of order at most \(C Q^2\). Before imposing acceptance,
freeze the independent tail \(\psi\), so \(\Phi=\psi+\mathcal L a\)
with \(a\in\mathcal H\). We work for almost every tail, on the
set of convergence of the field and its required derivatives.
The law of \(a\) at this stage is standard Gaussian. All ball
indicators below refer to the total field. In particular, adding
\(\mathcal L h\) to an accepted field with \(\|h\|\le1\) gives a
field in \(2\mathcal A\).

For a candidate sequence \(Y=(z_{i+1},\ldots,z_j)\) write
\[
 (u_l,v_l)=P_0(z_{l-1}),\quad z_l=(U_l,P_l),\quad
 y_l=(u_l,P_l),\quad b_l=1+W_{uP}(y_l).
\]
At fixed \(Y\) the \(y_l\) are fixed and the equations are affine
in \(a\). Their residuals are
\[
 R_l=(P_l+W_u(y_l)-v_l,\ U_l-u_l-W_P(y_l)),\qquad
 R=G_Y a+c_Y.
\]
At fixed \(a\) the derivative in \(Y\) is block lower triangular,
with diagonal blocks
\(\left(\begin{smallmatrix}0&b_l\\1&-W_{PP}(y_l)\end{smallmatrix}\right)\).
Thus \(H_Y(a)=|\det D_YR|=\prod_l |b_l|\).

Let \(\mathcal G\) consist of candidate sequences in the fixed
coordinate domains with pairwise distinct \(y_l\) and nonzero
\(\omega(y_l)\). We require all the \(y_l\) to lie in the same
fixed chart of \(x\) from Section~\ref{sec:window}, even when we
discard the restriction to \(E_F\). On \(\mathcal G\) the matrix
\(G_Y\) has full row rank. Indeed put
\[
 B(y)=2-\cos(\sigma u)-\cos(\sigma P),\qquad y=(u,P).
\]
The equality \(B(y_s-y_l)=0\) would imply \(x(y_s)=x(y_l)\),
and hence \(y_s=y_l\). Write \(y^{(m)}\) for the \(m\)th component of \(y\).
For \(i<s\le j\), \(m=1,2\), the trigonometric polynomial
\begin{equation}\label{w:witness}
 \frac{\sin(\sigma(y^{(m)}-y_s^{(m)}))}{\sigma\omega(y_s)}
 \prod_{\substack{i<l\le j\\l\ne s}}\frac{B(y-y_l)}{B(y_s-y_l)}
\end{equation}
has order \(O(p)\). After multiplication by \(\omega\) it gives
the \(m\)th coordinate gradient at \(y_s\) and zero gradients
elsewhere on the sequence. Whenever the constant mode is omitted,
we subtract the constant coefficient of each interpolating polynomial
at the end. This preserves all the requisite derivatives since then
\(\omega\equiv1\).

Use the notation
\[
 K_Y=\ker G_Y,\qquad a_Y=-G_Y^\top(G_YG_Y^\top)^{-1}c_Y,\qquad
 \pi_Y=\frac{(2\pi)^{-p}e^{-\|a_Y\|^2/2}}
                 {\sqrt{\det(G_YG_Y^\top)}} .
\]
Let \(\gamma_V\) and \(\phi_V\) be standard Gaussian measure and
its density on a Euclidean subspace \(V\). For any nonnegative
Borel function \(g(Y,a)\) vanishing unless \(\psi+\mathcal L a\)
belongs to \(2\mathcal A\), we have
\begin{equation}\label{w:G}
\begin{split}
 &\int_{\mathcal H}{\bf1}_{\{Y(a)\in\mathcal G\}}
                   g(Y(a),a)\,d\gamma_{\mathcal H}(a)\\
 &=\int_{\mathcal G}\pi_Y\int_{K_Y}g(Y,a_Y+w) H_Y(a_Y+w)
                                      \,d\gamma_{K_Y}(w)\,dY .
\end{split}
\end{equation}
Here \(Y(a)\) is the true output sequence. We take the integrand
on the left to be zero if the sequence is undefined or leaves
the prescribed domains. The inner Gaussian on the right is a
reference measure. The density of the joint integral retains
the factor \(H_Y\).

For fixed \(Y\), before imposing the ball restriction, \(\pi_Y\)
is the density of \(R(Y,a)\) at zero. Thus \eqref{w:G} has the
form of a weighted Kac--Rice formula for the zeros of
\(Y\mapsto R(Y,a)\), with Jacobian \(H_Y\). Compare
Mathis and Stecconi~\cite[Proposition~6.1]{MS24}. We derive the
identity directly so that the test function can depend on the
full coefficient vector \(a\).

To prove \eqref{w:G}, partition \(\mathcal G\) by the first
invertible set of \(2p\) columns. Write \(G_Y=(V,Z)\), \(a=(s,t)\)
accordingly. At fixed \(t\) solve \(s=-V^{-1}(c_Y+Zt)\). Implicit
differentiation gives
\[
 D_Ys=-V^{-1}(D_YR)|_{a\ {\rm fixed}},\qquad
 |\det D_Ys|=H_Y/|\det V|.
\]
This includes the variation of \(G_Y\). On the indicated support,
uniqueness of the orbit gives multiplicity one. The change of variables
on each Borel piece follows by restricting local inverse charts in
the open set where the minor is invertible and the Jacobian is
nonzero. At fixed \(Y\) the volume factor for parametrising the
affine solution space by \(t\) is
\[
 \sqrt{\det(I+Z^\top(VV^\top)^{-1}Z)}
      =\frac{\sqrt{\det(G_YG_Y^\top)}}{|\det V|}.
\]
Cancelling the minor and using \(a_Y\perp K_Y\) proves \eqref{w:G}.
One can also check the direction of the Jacobian on each local
implicit branch. Differentiating \(R(Y(a),a)=0\) gives
\(D_aY=-(D_YR)^{-1}G_Y\),
so the normal Jacobian of the output map is
\[
 \sqrt{\det(D_aY\,D_aY^\top)}
       =\frac{\sqrt{\det(G_YG_Y^\top)}}{H_Y}.
\]
Both sides of \eqref{w:G} define the same measure on the graph
\(R=0\) in the indicated domains. One may complete that measure
after the change of variables. In the estimates below we can
always drop the source restriction after shifting the starting
point, keeping the fixed bounded region. This leaves Borel tests
of the outputs and the coefficients.

Only now do we choose orthogonal coordinates in \(K_Y\). All such
bases used below can be chosen measurably by projecting coordinate
vectors and applying Gram--Schmidt in order on each rank stratum.
The empty sequence has \(\pi_Y=H_Y=1\), \(a_Y=0\),
\(K_Y=\mathcal H\).

On a true orbit, equality of mixed points is equivalent to equality
of outputs. By invertibility any repetition implies a return to
\(z_0\). Up to the first such return the outputs are pairwise
distinct, and the last equals \(z_0\). At fixed \(z_0\) this is a
null constraint on the last output in \eqref{w:G} for that prefix.
After integration and a finite union we may thus discard repetitions.

\subsection{Two estimates at specified times}
In the next two estimates area refers to starting points in \(E_F\)
and we restrict to distinct outputs of nonzero weight in the
sequence being tested. For a perturbation vector \(h\in\mathcal H\)
the function whose derivatives we prescribe is \(\omega\mathcal L h\).

For \(1\le t<q\) let \(\mathcal C_t\) be the minimum norm giving
zero gradients at all \(q\) outputs, Hessian \(I\) at \(y_t\) and
zero Hessians at the other outputs. For \(i<j\) let
\(\mathcal J^\sharp_{ij}\) be the larger of the two minimum norms
giving the coordinate gradients at \(y_j\), subject to
\[
  \nabla(\omega\mathcal L h)(y_l)=0,\qquad
  \partial_{uP}(\omega\mathcal L h)(y_l)=0\qquad(i<l<j).
\]
There is no condition at \(i\). An infeasible minimum is infinite.
These quantities are measurable by linear algebra on rank strata.

\begin{lemma}\label{w:fixed}
For \(s\ge1\), \(J,r>0\), we have
\begin{align}
 \mathbb E_{\mathcal A}
   |\{D(0,t,q)\ge s,\ \mathcal C_t\le J\}|
       &\le C J e^{-s},\label{w:angle}\\
 \mathbb E_{\mathcal A}
   |\{|z_j-z_i|\le r,\ \mathcal J^\sharp_{ij}\le J\}|
       &\le C J^2 r^2.\label{w:5a}
\end{align}
\end{lemma}

\begin{proof}
For \eqref{w:angle} enlarge the set of starting points from
\(E_F\) to the fixed bounded region, keeping the restrictions on
the outputs. Apply \eqref{w:G} to the whole orbit.
At fixed \(Y\), normalise the minimiser for \(\mathcal C_t\) to
a unit vector \(e\) in \(K_Y\). Freeze its orthogonal complement
in \(K_Y\), leaving the coordinate \(\xi\) along \(e\). All \(b_l\)
are constant along this line. Only the two diagonal second derivatives
at \(y_t\), denoted by \(\alpha=W_{uu}\) and \(\gamma=W_{PP}\),
change, both by \(h=\Delta\xi/\mathcal C_t\).

Write the past and future derivative matrices as \(MA_0,N\), where
\(M=DS_W\) at step \(t\) and \(A_0\) includes \(DP_0(z_{t-1})\).
Both \(A_0\) and \(N\) are fixed. Choose a unit vector \(v\)
maximising \(|A_0v|\) and put \(x=A_0v\). By \eqref{w:gen},
\[
 w=Mx=(b_t x_1+\gamma p',p'),\qquad
 p'=(x_2-\alpha x_1)/b_t,\qquad
 \det(w,\partial_h w)=-x_1^2-(p')^2 .
\]
The accepted part of the line is an interval by convexity.
There \(\left(\begin{smallmatrix}b_t&\gamma\\0&1\end{smallmatrix}\right)\)
is within \(\sqrt2/8\) of \(I\), whence
\[
 (1+\sqrt2/8)^{-2}\le|\partial_h\arg w|\le (1-\sqrt2/8)^{-2}.
\]
The angle varies monotonically by less than one radian since
\(\alpha\) varies by at most \(1/4\). Both \(M\) and \(M^{-1}\)
are bounded, so \(|w|\ge c\|MA_0\|\). For a least expanded
right singular line \(s_N\) of \(N\), the loss condition implies
\[
 |\sin\angle(w,s_N)|\le\frac{|Nw|}{\|N\|\,|w|}
 \le C\frac{\|NMA_0\|}{\|N\|\|MA_0\|}\le C e^{-s}.
\]
Thus the allowed \(\xi\)'s have total length at most
\(C\mathcal C_t e^{-s}\). This argument uses the same test
vector throughout the line.

From any accepted \(\xi\), the unit interval in the direction of
zero lies in the doubled ball and has Gaussian density at least
\(e^{-1/2}\phi_{\mathbb R}(\xi)\), even if it crosses zero.
The supremum of the accepted density is therefore bounded by a
constant times the Gaussian mass of the doubled slice. Since
\(H_Y\) is constant on this line, we can bound the inner integral
by \(CJe^{-s}\) times the integral with the doubled ball alone.
Applying \eqref{w:G} backwards bounds the
remaining mass by one for each starting point and tail. Integrate
over the bounded region of starting points and over the tail, then
divide by \(\Pr(\mathcal A)\).

For \eqref{w:5a}, first shift the starting point to \(z_i\)
for each accepted field by area preservation and invariance.
Enlarge the source to the fixed bounded region and drop restrictions
outside the subwindow. Now fix \(z_i\) and the tail.
Here the orbit Jacobian would
generally vary as we move the last output. We make each factor of
the preceding Jacobian an output in its own right. For every
\(i<l<j\) add a real variable \(s_l\) and the residual
\(1+W_{uP}(y_l)-s_l\). On the solution set the diagonal block
in \((U_l,P_l,s_l)\) is
\[
 \begin{pmatrix}
 0&s_l&0\\ 1&-W_{PP}(y_l)&0\\0&W_{uPP}(y_l)&-1
 \end{pmatrix}.
\]
Its determinant has modulus \(|s_l|\). The last step keeps just
its two original equations.

The enlarged rows still have full rank. In addition to
\eqref{w:witness}, at an earlier index \(s\) use
\[
 \frac{\prod_{m=1}^2\sin(\sigma(y^{(m)}-y_s^{(m)}))}{\sigma^2\omega(y_s)}
 \prod_{\substack{i<l\le j\\l\ne s}}
       \left(\frac{B(y-y_l)}{B(y_s-y_l)}\right)^2 .
\]
After weighting, all gradients vanish and the earlier mixed
derivatives give the coordinate vector at \(s\). These polynomials
of order \(O(p)\) also cancel any unwanted mixed derivatives in
the gradient interpolation. Thus \eqref{w:G} applies with the
additional differentials \(ds_l\) and with Gaussian normalisation
\((2\pi)^{-m/2}\) for \(m\) rows. We use \(m=3(p-1)+2\) for
the full system and \(m=3(p-1)\) for the earlier outputs alone.

Use a subscript \(-\) for the earlier system, including every
\(s_l\), and \(*\) for the final two rows. Set
\[
 B_*=G_*|_{K_-},\quad V=\operatorname{ran} B_*^\top,\quad
 U=\ker B_*\subset K_-,\qquad
 B_*v=-c_*-G_*a_-,\quad v\in V.
\]
Then \(\dim V=2\), \(K_-=V\oplus U\), and the last equation
determines \(v\) uniquely. The Schur complement in \(G_YG_Y^\top\)
is \(G_*{\rm proj}_{K_-}G_*^\top=B_*B_*^\top\). Hence
\begin{equation}\label{w:split}
 K_Y=U,\qquad a_Y=a_-+v,\qquad
 \pi_Y=\pi_-\,\frac{\phi_V(v)}{\sqrt{\det(B_*B_*^\top)}} .
\end{equation}
Up to signs, the columns of \((B_*|_V)^{-1}\) are the minimum
norm solutions defining \(\mathcal J^\sharp_{ij}\). Their area
is at most \(J^2\) on the event of interest. Also \(|b_j|\le9/8\).

The earlier factor \(H_-=\prod_{i<l<j}|s_l|\) is constant throughout
\(a_-+K_-\). Indeed the earlier residuals, including the equations
for \(s_l\), stay zero on this affine space. On the doubled ball
uniqueness identifies their solution with the true earlier outputs.
For \(u\in U\) with \(a_-+v+u\) accepted, translate
\(v\) by every \(h\in V\) with \(\|h\|\le1\) and
\(\langle v,h\rangle\le0\). This region has area at least \(\pi/2\).
The field stays in \(2\mathcal A\) and
\(\phi_V(v+h)\ge e^{-1/2}\phi_V(v)\). Integrating first on this
region and then in \(u\) gives
\begin{align*}
 &\phi_V(v)\int_U({\bf1}_{\mathcal A}H_-)(a_-+v+u)\,d\gamma_U(u)\\
 &\hspace{12mm}\le C\int_{K_-}({\bf1}_{2\mathcal A}H_-)(a_-+w)
                                                   \,d\gamma_{K_-}(w).
\end{align*}
The right side is independent of the candidate last output, even
though \(V\) may depend on it. We have kept the earlier equations
and released the last two. There is no disjointness requirement
on the translated half-discs for different last outputs.
Inserting this bound and
\eqref{w:split} into \eqref{w:G}, we integrate \(dz_j\) over
the radius \(r\) disc, paying \(\pi r^2\). We now reverse
\eqref{w:G} for the earlier outputs, including \emph{all} the
\(ds_l\). The resulting mass is at most one. This also works for
\(p=1\) by the empty sequence convention. Integration over the
tail and starting point and division by \(\Pr(\mathcal A)\)
prove \eqref{w:5a}.
\end{proof}

\subsection{Interpolation along an expanding segment}
We now pass from estimates at specified times to an alternative
holding simultaneously throughout a segment. Use the scales
\begin{equation}\label{w:scales}
 \begin{array}{llll}
 d=Q^{0.99}, & n=\lceil Q^{0.15}\rceil, & w=Q^{0.05}, & v=Q^{0.22},\\
 b=\lceil Q^{0.02}\rceil, & f=Q^{-0.32}, & A=Q^{0.91}, & R=Q^{0.02}.
 \end{array}
\end{equation}
Suppose \(D_Q\ge d\) and let \(k=Q\). By \eqref{w:loss},
\(X(0,k)\ge d/2\). Starting at \(k\), move left until the first
\(a\) with \(X(a,k)\ge d/4\). Neighbouring values differ by at
most \(\log L\), so \(a\ge1\). By submultiplicativity and the
inverse norm identity, for every \(a\le t\le k\),
\begin{equation}\label{w:segment}
 X(a,k)\ge d/4,\qquad
 D(0,t,q)\ge d-2X(t,k)\ge d/2-2\log L\ge d/3.
\end{equation}

Kaloshin and Hunt~\cite[Section~2.1]{KH07} use products of distances
along a recurrent trajectory to quantify the cost of Newton
interpolation. Close returns likewise make the denominators in
\eqref{w:witness} small. We impose zeros on whole groups of points
at once, so that only distances within a single cluster enter
the sums in \eqref{w:cost}.

Divide the \(q\) output times in chronological order into groups
of \(\lfloor n^2/4\rfloor\), allowing a shorter last group.
There are \(G=O(Q^{0.70})\) groups. For each group \(g\), choose
a real polynomial \(P_g\) of total degree at most \(n\) vanishing
at all \(x_l\) of that group, with coefficient \(\ell^1\) norm
one. There are \(\binom{n+2}{2}\) unknowns. Projection onto the
nullspace and normalisation of the first nonzero projected basis
vector give a Borel choice without a condition number estimate.
Call a group bad at \(t\) if \(|P_g(x_t)|<e^{-nw}\), and good
otherwise.

Join two output times when the physical points have distance at
most \(e^{-v}\). Denote the connected component of \(t\) by
\(\mathcal P(t)\) and call it a cluster. Its spatial diameter is
at most \(2Qe^{-v}\). Consider a time satisfying
\begin{equation}\label{w:cheap}
 \#\{g\text{ bad at }t\}\le fG,\qquad |\mathcal P(t)|<b .
\end{equation}
The bad groups contain at most \(C Q^{0.68}\) times in total.
At every \(j\in\mathcal P(t)\) and for each good group at \(t\)
we have \(|P_g(x_j)|\ge e^{-nw}/2\), since
\(\|\nabla P_g\|\le Cn\) on \([-1,1]^2\) and \(nw=o(v)\).
Thus all cluster members belong to bad groups. We keep the same
division into good and bad groups at \(t\) for the entire cluster.

Write \(\ell_{lj}=\log^+(1/|z_l-z_j|)\). For \(i<j\) in
\(\mathcal P(t)\) we claim
\begin{equation}\label{w:cost}
\begin{split}
 \log^+\mathcal J^\sharp_{ij}
 &\le A/8+2\!\!\sum_{\substack{l\in\mathcal P(t)\\ i<l<j}}\ell_{lj},\\
 \log^+\mathcal C_t
 &\le A/8+4\!\!\sum_{l\in\mathcal P(t)\setminus\{t\}}\ell_{lt}.
\end{split}
\end{equation}
For the first bound form the product
\[
 \prod_{g\ {\rm good}}\left(\frac{P_g(x(y))}{P_g(x_j)}\right)^3
 \prod_{\substack{i<l<j\\l\ {\rm in\ a\ bad\ group}}}
                         \frac{B(y-y_l)}{B(y_j-y_l)} .
\]
Multiply it by the initial sine factor of \eqref{w:witness} at
\(s=j\). Each good group contributes zeros of order at least
three. At the other required points \(B\) has a double zero
with \(B_{uP}(0)=0\), so the mixed derivative vanishes there too,
even after multiplication by the weight. At \(y_j\) the product
before the sine factor equals one. This supplies both gradient
interpolants. The construction can use the whole sequence although
the minimum in \(\mathcal J^\sharp_{ij}\) involves only the
subwindow.

For the second bound put \(j=t\), use fourth powers for good
groups and squared \(B\)-ratios for every bad-group time other
than \(t\) in the full window. Multiply by
\(B(y-y_t)/(\sigma^2\omega(y_t))\). After weighting, the value
and gradient at \(y_t\) vanish and the Hessian is \(I\).
At every other output all derivatives through order two vanish.
Each construction divides by the target weight just once.

To estimate the norms, \(B(y_j-y_l)\ge c|z_j-z_l|^2\) by the
coordinate assumptions. Each bad-group point outside the cluster
costs \(O(1+v)\) in the logarithm, since its distance exceeds
\(e^{-v}\). Inside the cluster we retain the actual distances.
The absolute Fourier sum of \(P_g(x(y))\) is at most one, by
the same property of each sine. Before multiplication by the
weight, the order of either interpolant is at most
\(N=C(Gn+Q^{0.68}+b)=O(Q^{0.85})\). Its absolute Fourier sum
bounds the norm in standard Gaussian coordinates up to the factor
\(C\lambda^{-1}\max_{|\mu|_1\le N}\nu_\mu^{-1}\).
Consequently all logarithmic costs apart from the displayed sums
in \eqref{w:cost} are bounded by
\[
 C\big(1+\log^+(1/\lambda)+w+Gnw+Q^{0.68}(1+v)+b+
                          Q^{0.85}\log(2Q)\big)
 \le C Q^{0.90}\le A/8 .
\]
This proves \eqref{w:cost}.

\subsection{Distances ordered within a cluster}
We need the first bound in \eqref{w:cost} precisely when the
second one is too expensive. Order each cluster containing a
time as in \eqref{w:cheap} chronologically. Let \(h\) be the
difference of the ranks of two members \(i<j\) in this ordering.
If a pair violates the separation bound, that is, if
\begin{equation}\label{w:close}
 |z_j-z_i|\le e^{-Ah^3},
\end{equation}
choose a violating pair of least rank difference in this cluster.
Of the \(h-1\) intervening members, the \(l\)th nearest to
\(z_j\) has distance at least
\(\tfrac14\exp(-A(h/(l+1))^3)\). Indeed, otherwise the \(l\)
points and the two endpoints would all have pairwise distances
less than \(\exp(-A(h/(l+1))^3)\), by \eqref{w:close}.
Two of their ranks differ by at most \(h/(l+1)\), contradicting
minimality. Thus
\[
 \log^+\mathcal J^\sharp_{ij}
 \le A/8+O(h)+2Ah^3\sum_{r=2}^\infty r^{-3}
 \le 3Ah^3/4 .
\]
For each \emph{fixed} triple \(i,j,h\) we now discard all points
satisfying \eqref{w:close} and
\(\mathcal J^\sharp_{ij}\le e^{3Ah^3/4}\). By \eqref{w:5a} their
expected area is at most \(C e^{-Ah^3/2}\). A union over the
triples costs only a polynomial factor. In particular we have
placed no conditioning on the choice of the cluster or the pair.

For any remaining \(t\) satisfying \eqref{w:cheap}, the \(l\)th
nearest other cluster member has distance at least
\(\tfrac12\exp(-A((b-1)/l)^3)\) from \(z_t\). Otherwise among the
\(l+1\) points two ranks would differ by at most \((b-1)/l\),
giving a pair as in \eqref{w:close}. Summing \(l^{-3}\) in
\eqref{w:cost} gives \(\log^+\mathcal C_t\le CAb^3=O(Q^{0.97})\).
Apply \eqref{w:angle} with \(s=d/3\) and \(J=e^{CAb^3}\) at
every specified time, discarding a further expected area at most
\(Cq e^{-d/4}\).

The two unions together cost \(O(e^{-cQ^{0.91}})\) in expected
area. Outside the exceptional sets, \eqref{w:segment} now forces
every \(t\in[a,k]\) of a window with \(D_Q\ge d\) to satisfy at
least one of
\begin{equation}\label{w:types}
 \begin{array}{ll}
 {\rm I} & |\mathcal P(t)|\ge b,\\
 {\rm II} & \#\{g\text{ bad at }t\}> fG.
 \end{array}
\end{equation}
From here on we fix the map.

\subsection{A finite list of curves}
For a given orbit choose \(s=\lceil4f^{-1}\log(2Q)\rceil\) groups
independently and uniformly with replacement. The chance of missing
all bad groups at a particular time of type II is at most \(e^{-sf}\).
Since \(2Qe^{-sf}<1\), there is a list hitting every time of type II.
This sampling only proves the existence of a finite list.

Round each chosen \(P_g\) to a polynomial \(\widetilde P\) on a
coefficient mesh \(e^{-2nw}/(n+1)^2\). The error in coefficient
\(\ell^1\) norm is at most \(e^{-2nw}\), leaving the norm in
\([1/2,2]\). The logarithm of the number of possible ordered lists
is at most
\begin{equation}\label{w:lists}
 Cs n^2(nw+\log(2n))=O(Q^{0.82}\log Q).
\end{equation}
For each rounded list put
\[
 \Gamma=B_x\cap\bigcup_{\widetilde P}
       \{x\mid \widetilde P(x)=\pm e^{-nw/2}\},\qquad
 \delta=e^{-w/10}.
\]
No listed polynomial is identically equal to either level. Thus
\(\Gamma\) is a compact union of pieces of plane algebraic curves,
possibly including isolated points. The number and degrees of
the defining polynomials are bounded by powers of \(Q\).

At any type II point \(x_t\) some \(\widetilde P\) has modulus
at most \(2e^{-nw}\). If its modulus were at most \(e^{-nw/2}\)
throughout the square of half-side \(r=e^{-w/8}\) centred there,
tensor product interpolation at \(n+1\) equidistant nodes per
coordinate would bound its coefficient norm by
\[
 (n+1)^2(Cn/r)^{2n}e^{-nw/2}<1/2.
\]
Indeed the denominators of the one-variable Lagrange polynomials
are at least \((2r/n)^n\) in modulus and the numerator norms are
at most \(C^n\). The square lies in \(B_x\) by the uniform margin,
so a segment from \(x_t\) to a point exceeding the level meets
\(\Gamma\). Hence \({\rm dist}(x_t,\Gamma)\le\sqrt2 r\le\delta\).

\subsection{Counting short orbits near the curves}
Set
\[
 h=\left\lfloor\frac{w}{1000\log(2L)}\right\rfloor,\qquad
 \epsilon=e^{-R},\qquad \kappa=\delta^{3/5}.
\]
We use \(h\) henceforth for this time scale.

\begin{lemma}\label{w:curves}
Fix a map and a rounded list. For \(1\le r\le h\) consider true
segments \(x'_0,\ldots,x'_{r-1}\) of \(\mathcal F\) with
\(x'_j\in B_x\) and \({\rm dist}(x'_j,\Gamma)\le\delta\) for
every \(j\). They can be covered by at most
\(\exp(C(R+\log Q))\) classes of diameter at most \(C\epsilon\)
at every time.
\end{lemma}

\begin{proof}
We may assume \(\Gamma\ne\varnothing\). We decompose a single
step on the curves. To count longer segments we will enclose all
preimages of a given marked point at a given time on a single
starting arc in one interval. In this proof a polynomial bound
means a bound by \((Q/\epsilon)^C\), with \(C\) independent of
the length \(r\).

\smallskip
\noindent\emph{Initial arcs.}
Subdivide \(B_x\) by a regular grid parallel to its sides into
\(Q^{O(1)}\) closed boxes of diameter at most \(1/(10L)\).
Order the boxes once
and assign each point to the first box containing it. Taylor expansion of
\(\mathcal F\) about each centre to total degree
\(N=\lceil C(w+\log(2L))\rceil\) gives a piecewise polynomial
\(p\) with uniform error at most \(\delta\). Indeed the Cauchy
bound on the remainder is \(CL\sum_{j>N}(j+1)10^{-j}\).

Decompose \(\Gamma\) into marked points and disjoint open arcs
of diameter \(O(\epsilon)\), on each of which \(p\) has a single
formula. After interchanging coordinates if necessary each arc
has an analytic parametrisation
\[
 t\longmapsto(t,g(t)),\qquad a<t<b,\qquad
 f(t,g(t))=0,\quad f_\perp(t,g(t))\ne0,\quad |g'|\le1 ,
\]
for an irreducible factor \(f\), with \(\perp\) denoting the
second graph coordinate. All endpoints and isolated points are
marked. The counts of arcs and marks have polynomial bounds.

Here are details of the decomposition, including singular curves.
Take the distinct real irreducible factors and handle straight
lines separately. For a nonlinear factor \(f(x,y)\) make vertical
cuts at zeros of its leading coefficient in \(y\), and at the
abscissae of its intersections with
\[
 f_y=0,\qquad f_x\pm f_y=0,
\]
with other factors, the sides of the square, the subdivision
lines and a square grid of mesh \(\epsilon\). For any test
polynomial \(q'\) coprime to \(f\), the resultant in \(y\) is
nonzero and has degree at most \(2\deg f\deg q'\) by the
Sylvester determinant. Tests in \(x\) alone give cuts directly.
If a directional derivative above vanishes identically, the
factor depends on one linear coordinate and, if it has a real
zero, defines a line. A nonzero derivative has smaller degree
than \(f\). Cut the straight lines at intersections and grid
boundaries, counting coincident lines just once. On a straight
piece contained in a box boundary, the set of incident boxes is
constant between successive transverse cuts. The ordering thus
gives one polynomial formula on that piece as well.

On each open vertical strip the real roots are simple and can
be ordered continuously. The implicit function theorem gives
analytic graphs. A cutting line meets each factor other than
itself in at most its degree many points, which we mark. This
includes isolated singularities. Where the absolute slope exceeds
one on an arc, its projection to the other coordinate is strictly
monotone, so we can interchange the coordinates. The bounded
slope then gives unique endpoint limits. Mark the endpoints and
split any arc containing one. The asserted bounds follow by
multiplying the bounds for cuts, roots and grid lines. The same
resultant argument in graph coordinates shows that a polynomial
of polynomially bounded degree on any such arc either vanishes
identically or has only polynomially many zeros. Each arc is
relatively open and closed in the complement of the marks, since
there are finitely many arcs and their closures add only marks.

\smallskip
\noindent\emph{Following an orbit for one step.}
For \(y\in\Gamma\) put \(z=p(y)\). Each target arc in its own
graph coordinates supplies the candidate
\((z_\parallel,g(z_\parallel))\) if \(a<z_\parallel<b\).
All initial marks are candidates as well. This list of rules
stays fixed when we subsequently refine the source arcs.
Some candidate lies within \(\sqrt2\,{\rm dist}(z,\Gamma)\)
of \(z\). Indeed, if a nearest point is unmarked, write it as
\((t,g(t))\) and clip \(z_\parallel\) to \([a,b]\), obtaining
\(s\). Use endpoint values at the marks. Since \(s\) lies between
\(z_\parallel\) and \(t\),
\[
 |z-(s,g(s))|
 \le |z_\parallel-s|+|z_\perp-g(t)|+|s-t|
 \le \sqrt2\,|z-(t,g(t))|.
\]

Put \(E_j=(8L)^j\delta\), \(D'_j=LE_j+2\delta\).
For \(0\le j<h\) take \(2D'_j<\tau_j<3D'_j\), avoiding finitely
many values specified below. Define \(\mathsf P_j(y)\) to be
the first candidate in a fixed ordering within \(\tau_j\) of
\(p(y)\), leaving it undefined if none qualifies. Throughout
its domain
\begin{equation}\label{w:track}
 |\mathsf P_j(y)-\mathcal F(y)|\le\tau_j+\delta\le E_{j+1},
 \qquad E_h\le e^{-0.098w}=o(\kappa).
\end{equation}
The last estimate uses \(\log(8L)\le2\log(2L)\). For a true
segment \(x'_0,\ldots,x'_{r-1}\) as in the lemma choose a nearest
point \(y_0\) on \(\Gamma\). If \(|y_j-x'_j|\le E_j\) and a next
point is needed, \(p(y_j)\) is within \(D'_j\) of \(\Gamma\).
Thus \(y_{j+1}=\mathsf P_j(y_j)\) exists and
\[
 |y_{j+1}-x'_{j+1}|\le \tau_j+LE_j+\delta
          <4LE_j+7\delta\le E_{j+1}.
\]
This constructs the whole auxiliary segment with error
\(o(\epsilon)\).

To make these partial maps continuous on pieces, test the squared
distance to each point candidate against \(\tau_j^2\). For a
target arc test the two endpoint inequalities using
\(p_\parallel-a,p_\parallel-b\), then cut at zeros of
\begin{equation}\label{w:tests}
 f(p_\parallel,p_\perp+\tau_j),\qquad f(p_\parallel,p_\perp-\tau_j)
\end{equation}
on each source arc. An identically attained endpoint excludes
the open arc candidate. For \eqref{w:tests}, choose one interior
point of each source arc. At that point each test is a nonzero
polynomial in the variable \(\tau_j\), because the target factor
contains no complete vertical line in its graph coordinates.
Avoiding its finitely many roots for all pairs prevents identically
zero tests. Where the endpoint inequalities hold, the specified
root \(g(p_\parallel)\) is continuous. A change of eligibility
must therefore pass through a zero of \eqref{w:tests}. Other
roots can only add cuts. An identically satisfied equality for
a point candidate needs no cut.

Adjoin all these cuts for all \(j<h\) to the initial marks, giving
a set \(E\). Both \(|E|\) and the number \(M\) of remaining
arcs have polynomial bounds by the one-step degree estimates.
Each \(\mathsf P_j\) is either undefined throughout a remaining
arc or continuous and defined throughout it. At a mark the same
candidate rule applies pointwise.

\smallskip
\noindent\emph{Counting by time and mark.}
Let \(T_0={\rm id}\), \(T_j=\mathsf P_{j-1}\circ\cdots\circ
\mathsf P_0\) as partial maps. The distances \(d_i\) between
two auxiliary segments defined through time \(i+1\) satisfy
\begin{equation}\label{w:compare}
 d_i\le L(d_{i+1}+4\kappa),\qquad d_{i+1}\le Ld_i+4\kappa .
\end{equation}
This follows from \eqref{w:track} and \eqref{w:lip} on the entire
square, even if the partial maps fail to be injective.

Fix a remaining starting arc \(I\) with parameter \(t\).
For \(1\le j<r\), \(c\in E\), consider
\[
 S_{I,j,c}=\{t\mid y(t)\in I,\ T_j(y(t))\text{ is defined and equals }c\}.
\]
We include all prefixes, even those that cannot be continued.
For two points of this set \(d_j=0\). Iterating
\eqref{w:compare} backwards gives
\[
 d_0\le 4\kappa\sum_{u=1}^j L^u\le 8L^j\kappa .
\]
If the set is nonempty take the closed interval between its infimum
and supremum, intersected with the parameter interval. The
corresponding graph has diameter at most \(8\sqrt2 L^j\kappa\)
by the slope bound. The interval can contain parameters at which
the auxiliary orbit stops. For any two points in it admitting full
segments, the forward inequality in \eqref{w:compare} gives
\(d_i\le L^i d_0+4\kappa\sum_{u=0}^{i-1}L^u\), now with
\(d_0\le8\sqrt2 L^j\kappa\). Thus they remain within
\[
 C(2L)^{2h}\kappa\le C e^{-0.058w}=o(\epsilon)
\]
of one another.
A single class suffices for this entire interval.

Removing at most \((r-1)|E|\) such intervals from \(I\) leaves at most
\(1+(r-1)|E|\) connected intervals. If one contains a starting
point admitting a full segment, the first step, when needed,
is defined and continuous throughout. Its image avoids \(E\),
since any preimage of a mark has been removed. The connected
image lies in a single remaining arc. Induction gives the same
property through time \(r-1\). Thus each image has diameter
\(O(\epsilon)\). Each starting mark supplies at most one auxiliary
segment. Including the tracking error, we have at most
\[
 |E|+M\big(1+2(r-1)|E|\big)\le (Q/\epsilon)^C
\]
classes. This also covers \(r=1\) and curves consisting only of
isolated points. In particular the count requires no bound on
the number of components of an iterated preimage.
\end{proof}

\subsection{Using close copies in different time intervals}
Partition the full output window into consecutive intervals of
\(h\) times, allowing a shorter final interval. Independently of
this alignment, partition \([a,k]\) into blocks of \(h\) times,
again allowing a shorter last block. In every block containing a
time of type I, choose one such \(t\).

We claim that at least \(b\) distinct full-window intervals each
contain a point within \(e^{-v/2}\) of \(z_t\). If the cluster
already meets \(b\) intervals, its diameter suffices. Otherwise
two of its members \(i,i+p\) lie in the same interval, with
\(1\le p<h\). Put \(m_p=p\lceil h/p\rceil\in[h,2h)\).
Since \(t\le Q\) and \(2bh=o(Q)\), all times \(t+l m_p\),
\(0\le l<b\), are in the full window and lie in distinct intervals.
Comparing \(z_t\) to \(z_i\) and moving forward \(p\) steps gives
\[
 |z_{t+p}-z_t|\le (1+L^p)2Qe^{-v}.
\]
Telescope over steps of length \(p\), translating this pair
forward by at most \(2bh\) steps. We obtain
\begin{equation}\label{w:copies}
 \max_{0\le l<b}|z_{t+l m_p}-z_t|
 \le 4Qbh\,L^{2bh}(1+L^h)e^{-v}\le e^{-v/2},
\end{equation}
because \(bh\log(2L)=O(Q^{0.07})=o(v)\). This supplies the
copies even for clusters formed by short returns.

Let \(N_h\) be the number of full-window intervals. The sampling
argument used for the groups gives a list of at most
\(\lceil4(N_h/b)\log(2Q)\rceil\) intervals containing at least
one copy for every chosen \(t\). Record their indices and their
initial physical positions rounded on a mesh of size \(e^{-w}\).
For each block containing a time of type I, record this type,
the offset of \(t\) and the time of a copy in a listed interval.
The last two entries cost \(O(\log Q)\) in the logarithm of
the count. Many blocks may refer to the same interval.

For two orbits with the same record, go from the start of the
listed interval to the copy, compare with the chosen points,
then go forward or backward from those points to any time of the
block. The two orbit points at that time are within
\[
 C L^{2h}(e^{-w}+e^{-v/2})=o(\epsilon).
\]
Only true orbits enter this comparison. All remaining blocks
consist of type II times. Record one rounded polynomial list for
the entire segment, and one class from Lemma~\ref{w:curves} per
remaining block. For a fixed map the same classes work for every
orbit using that list. The change back to physical coordinates
preserves a diameter bound \(C\epsilon\).

Including \(a\), types and list lengths, the number \(\mathcal N\)
of possible records satisfies
\begin{equation}\label{w:records}
\begin{split}
 \log\mathcal N
 &\le C\big[Q^{0.82}\log Q
     +(1+Q/(bh))(w+\log Q)\log Q\\
 &\hspace{34mm} +(1+Q/h)(R+\log Q)\big]\\
 &\le C Q^{0.98}(\log Q)^2=o(d).
\end{split}
\end{equation}
Here we used \eqref{w:lists}, \(h\asymp Q^{0.05}/\log Q\)
and \(b\asymp Q^{0.02}\). Take one true representative for
each nonempty record. Its orbit from \(a\) to \(k\) gives the
centre of a tube of radius \(C\epsilon\) at every time, covering
all segments with that record.

\subsection{Integrating expansion inside a tube}
Fix a representative starting at \(z_*\) at time \(a\). With
\(r=k-a\), let
\[
 V=\{z\mid |F^i z-F^i z_*|\le C\epsilon,\ 0\le i\le r\}
\]
on the domain of these iterates. A small diameter alone gives no
pointwise bound on the derivative. We will bound its integral
using the variation of polynomials on lines.

Divide the \(r\) steps into \(J\le1+Q/\ell\) pieces of lengths
\(1\le r_i\le\ell=\lfloor R/(100\log(2L))\rfloor\). At the
corresponding representative point, \(G_i=F^{r_i}\) is bounded
and holomorphic on a complex polydisc of radius \(e^{-R/2}\).
Indeed the successive displacements from the representative are
at most \(C(2L)^\ell e^{-R/2}\ll L^{-1}\). On the concentric
polydisc of radius \(e^{-3R/4}\), the first two derivatives of
\(G_i\) have norm at most \(B_0=e^{CR}\), and its Taylor polynomial
\(U_i\) of total degree \(Q^2\) satisfies
\[
 \|U_i-G_i\|_{C^1}\le e^{-Q^2}.
\]
The Cauchy tail has radius ratio \(e^{-R/4}\). Even after one
derivative its logarithm is bounded by
\(-RQ^2/4+O(R+\log Q)\).

Put \(\Pi=U_J\circ\cdots\circ U_1\). On \(V\) the difference of
the polynomial and true positions after piece \(i\) is bounded
inductively by \(e^{-Q^2}(2B_0)^i\). The induction stays inside
the smaller polydiscs since
\(C\epsilon+e^{-Q^2}(2B_0)^Q<e^{-3R/4}\).
The two derivative matrices for each piece, evaluated at their
respective positions, differ by at most
\(e^{-Q^2}(1+B_0(2B_0)^J)\), and have norms at most \(2B_0\).
Telescoping their products yields
\begin{equation}\label{w:poly}
\begin{split}
 \sup_V\big(|\Pi-F^r|+\|D\Pi-DF^r\|\big)
     &\le e^{-Q^2+O(QR)}<1,\\
 \log\max(2,\deg\Pi)&\le 2J\log Q=O(Q^{0.98}(\log Q)^2).
\end{split}
\end{equation}

On \(V\) we have \(|\Pi|\le C'\) for a uniform constant.
Restrict a component of \(\Pi\) to a line parallel to either
coordinate axis. The resulting polynomial \(p\), if nonconstant,
has at most \(N=\max(1,\deg\Pi)\) intervals of monotonicity.
On each such interval the preimage of \([-C',C']\) is itself
an interval or empty, and the variation there is at most \(2C'\).
Thus the integral of \(|p'|\)
over the intersection with \(V\) costs at most \(2C'N\) regardless
of the number of components of that intersection. A constant
component contributes zero. Applying Fubini in both directions
in a bounded box and using \eqref{w:poly} gives
\[
 \int_V\|DF^r(z)\|\,dz\le C(1+N).
\]
In particular,
\begin{equation}\label{w:tube}
 |\{z\in V\mid \log\|DF^r(z)\|\ge d/4\}|
 \le \exp\big(-d/4+O(Q^{0.98}(\log Q)^2)\big).
\end{equation}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:window}]
By \eqref{w:segment} each covered segment has the expansion
required in \eqref{w:tube}. Pulling back by the area-preserving
\(F^a\) and summing over \eqref{w:records} gives an area bound
\(C e^{-d/8}\) for each map. The deep-loss set left after removing
small weights, first returns and the two unions of events at
specified times is jointly measurable. We integrate its per-map
bound, so neither the representatives nor the curve decompositions
need be chosen measurably across maps. Adding the exceptional
areas proves \eqref{w:S3}. Each bound used only the uniform
hypotheses of the theorem, so the constants and the threshold for
\(Q\) are uniform as well.
\end{proof}

For later use, if \eqref{w:S1} has empty exceptional set, then
\eqref{w:loss} gives \(D_Q\le 2Q\log L\), and \eqref{w:S3} yields
\begin{equation}\label{w:deep}
 \mathbb E_{\mathcal A}\frac{1}{2Q}
 \int_{E_F} D_Q\,{\bf1}_{\{D_Q\ge Q^{0.99}\}}\,dz_0
             \le C e^{-c Q^{0.91}} .
\end{equation}
The same bound, with changed constants and \(Q\) replaced by
\(Q_0\) on the right, holds for the sum of the left sides over
\(Q=2^j Q_0\), \(j\ge0\), whenever the hypotheses hold uniformly
for that sequence under the same law.

%% file: returns.tex
\section{Realising a smooth return}\label{sec:returns}

We now construct the return used in Theorem~\ref{thm:main}.
One passage along a homoclinic loop will give us a shear composed
with a quarter turn and a small nonlinear change of coordinates.
This change is much larger than the error we can afford in the
return. We first show how to remove it to finite order. The
cancellation works with prescribed coefficients at successive
passages, a freedom we shall need when spacing the entrances
along the loop.

Fix \(\rho>0\) and \(0<\alpha\le1\). Our step size
\(\tau\asymp_\rho\varepsilon\) will be specified by the flight time
outside a saddle neighbourhood. We use the scales
\begin{equation}\label{b:scales}
\begin{gathered}
 k=\lceil\tau^{-2-\alpha}\rceil,\qquad \ell=e^{-\tau k},\qquad
 \mu=\tau^{1+\alpha/4},\qquad M_c=\lfloor\tau^{-1-\alpha/2}\rfloor,\\
 N\le C\tau^{-\alpha/16},\qquad m_0\asymp\tau^{-1},\qquad
 p=N(k+m_0),\qquad T=p\lceil\tau^{-500}/p\rceil,\qquad J=\mu^2\ell .
\end{gathered}
\end{equation}
There are \(N\) passages, with \(N\) odd. Each takes \(k\) saddle steps
and \(m_0\) steps around the outer arc, including the landing step. We truncate a deterministic Fourier series at order
\(M_c\). The area factor of an entrance chart is \(J\), and \(T\)
is the physical time at which we will estimate expansion. Constants
may depend on \(\rho,\alpha\), the fixed model and the finite orders
of differentiation and approximation. They are uniform in small
\(\tau\) and in the accepted perturbation. We make no uniformity
assumption as \(\alpha\) tends to zero.

\subsection{A product of controlled length}
Write
\[
 V_\psi(x,y)=(x,y+\psi(x)),\qquad R(x,y)=(y,-x),\qquad
 H_\psi=V_\psi R .
\]
Products act from right to left. Turaev~\cite[Theorem~2]{Tur03}
proved that products of polynomial H\'enon-like maps approximate
symplectic maps of the plane on compact sets. For the generation of
Hamiltonian maps by shears, see \cite{BT25}. Here we need control of both the
number of factors and the derivatives of every partial product.

\begin{lemma}\label{b:word}
Let \(G\) be a fixed compactly supported smooth area-preserving
diffeomorphism of the plane. Fix a closed disc containing the unit
disc in its interior. For every \(D,\eta>0\) there is an odd integer
\(N_0\le C\tau^{-\eta}\) and a family of smooth functions \(\phi_i\)
of one variable such that, on the chosen disc,
\begin{equation}\label{b:prefix}
 P_0={\rm id},\qquad P_i=H_{\phi_i}\cdots H_{\phi_1},\qquad
 \|P_{N_0}-G\|_{C^9}\le C\tau^D .
\end{equation}
On every fixed ball the maps \(P_i,P_i^{-1}\) and the individual
factors have uniform bounds at every fixed order. The same holds
for the \(\phi_i\) on fixed bounded intervals.
\end{lemma}

\begin{proof}
Set \(D_*=R^{-1}G\). The path
\[
 z\longmapsto \frac{D_*(tz)-D_*(0)}{t}+tD_*(0)
\]
extends smoothly at \(t=0\) to \(DD_*(0)z\) and ends at \(D_*\).
Every member preserves area. Precede it by a path in
\(SL(2,\mathbb R)\) from the identity to \(DD_*(0)\), and
reparametrise smoothly on \([0,1]\) so the isotopy is stationary
near the join and the endpoints. Its velocity in the moving image
is divergence free, hence of the form \(X_H=(H_y,-H_x)\) on the
plane. Choose \(H(t,0)=0\), so \(H\) vanishes near the time
endpoints. Cut it off outside a neighbourhood of the entire track
of a slightly enlarged disc. Extend it periodically in space with
a large fixed period and by zero past the time endpoints. The
time-one map on the required disc is still \(D_*\).

Take \(m=\lceil\tau^{-\eta/4}\rceil\) and keep the spatial Fourier
modes \(|j|_1\le m\), pairing opposite frequencies. For every fixed
order of space and time differentiation the sum of the norms of
the mode fields is bounded, and the discarded sum is \(O(m^{-b})\)
for any fixed \(b>0\), by integration by parts. Comparing the
variational equations on \([0,1]\) gives the same error for the
time-one map in \(C^9\).

Split the truncated field in \((t,z)\) into \(\partial_t\) and
the fields \((0,X_{H_j(t,\cdot)})\) of the real modes. In one
step of length \(h\), take half steps in order and then in reverse
order. The linear term is the sum of the fields and the resulting
method satisfies \(S_{-h}=S_h^{-1}\). If the first difference from
the exact flow is \(h^v E\), comparison of \(S_{-h}S_h\) with the
corresponding exact product gives \((1+(-1)^v)E=0\). Thus the
method has order at least two. From even order \(b\) pass to order
\(b+2\) by the symmetric composition of \cite[Sections~3--4]{Yos},
\[
 S_{a h}S_{(1-2a)h}S_{a h},\qquad a=(2-2^{1/(b+1)})^{-1}.
\]
Indeed \(2a^{b+1}+(1-2a)^{b+1}=0\) kills the leading error, and
symmetry excludes the next even power. The extensions above allow
all the negative steps.

Choose an even \(b>4D/\eta\). We need a remainder uniform in the
number of modes. Include \(h\) as a frozen coordinate. A substep
with coefficient \(c\) is the time-one map of the field
\((0,chY_j(t,z))\), where \(Y_j\) can also be the time translation.
For \(|h|\le1\) the sum of the \(C^{b+12}\) norms of these fields
in one step is bounded by a constant depending on the order and
the sum of the mode norms. Regard their successive flows as one
piecewise time-dependent flow. The first variation is bounded
by the exponential of the integrated derivative bound. Each
higher variation has an inhomogeneous term consisting of field
derivatives applied to lower variations, so induction and
integration give uniform bounds. The exact flow has the same
bounds. Taylor expansion in \(h\) now gives a local \(C^9\)
error at most \(C_b|h|^{b+1}\).

At \(h=1/m\), differentiating only in \((t,z)\), every consecutive
product of substeps in the \(m\) steps and its inverse have
integrated field norms \(O_b(mh)=O_b(1)\) at each fixed order.
Here each absolute duration is weighted by the norm of its own
field. This bounds derivatives of all such products and their
values on bounded sets. Replacing the steps one at a time and
using the tenth derivative bound to compare ninth derivatives
gives total error \(O(m^{-b})\). The clock changes only in the
time translations. Thus the spatial factors start at predetermined
times. In particular, if an extended prefix sends \((0,z)\) to
\((t_i,P(z))\), its inverse at \((t_i,w)\) has spatial component
\(P^{-1}(w)\). The \(t_i\) stay bounded by the total absolute
duration of the time translations.

At the specified time each spatial mode is a Hamiltonian depending
on one linear coordinate. A rotation makes its flow a vertical
shear. Split each rotation into two rotations of angles at most
\(\pi/2\) in modulus. A counterclockwise rotation of angle
\(\theta\) is the product of a horizontal, a vertical and a
horizontal linear shear with coefficients
\(-\tan(\theta/2),\sin\theta,-\tan(\theta/2)\), respectively.
Use
\[
 R=H_0,\qquad V_\psi=H_\psi R^3,\qquad
 (x+\psi(y),y)=R^{-1}V_{-\psi}R(x,y).
\]
Each mode uses a bounded even number of \(H\)'s. A prefix can
end inside just one such decomposition, whose factors and inverses
are uniformly bounded on fixed balls at each fixed order. This
gives the asserted bounds, including those on the shear functions.
Finally multiply by \(R\) on the left. The length is odd and at
most \(C_b m^3\le C\tau^{-\eta}\), with the error in
\eqref{b:prefix}.
\end{proof}

\subsection{Cancelling the transverse distortion}
We take \(D=3000\), \(\eta=\alpha/16\) from now on. The outer
flight will introduce the local area-preserving map
\begin{equation}\label{b:xi}
 \Xi_{\beta,\mu}(x,y)=
 \left(x(1+\mu\beta y)^2,\frac{y}{1+\mu\beta y}\right).
\end{equation}
Each \(\beta\) may be prescribed separately in a fixed compact
interval.

\begin{lemma}\label{b:eliminate}
Let \(n=6008\). Given \(n+1\) coefficients \(\beta_j\) and a
factor \(H_\phi\) of Lemma~\ref{b:word}, one can choose
\(\psi_1,\ldots,\psi_{n+1}\) so that on any prescribed fixed ball
\begin{equation}\label{b:cancel}
 (H_{\psi_{n+1}}\Xi_{\beta_{n+1},\mu})\cdots
 (H_{\psi_1}\Xi_{\beta_1,\mu})
       =H_\phi+O_{C^9}(\mu^{D+1}).
\end{equation}
The intermediate images lie in a fixed larger ball and the
\(\psi_j\) are uniformly bounded at each fixed order on every
fixed bounded interval.
\end{lemma}

\begin{proof}
Put \(\theta=2\pi\cdot1501/n\), \(t=2\cos\theta\), and define
\[
 M=\begin{pmatrix}0&1\\-1&t\end{pmatrix},\qquad
 a_j=e_1^{\mathsf T}M^j
   =\frac{(-\sin((j-1)\theta),\,\sin(j\theta))}{\sin\theta}.
\]
As \(1501\) and \(n\) are coprime, \(M^n={\rm Id}\) and
\(M^{n/2}=-{\rm Id}\). Since
\(\det(a_j,a_l)=\sin((l-j)\theta)/\sin\theta\), the first \(n/2\)
rows give distinct projective directions. Take
\[
 \psi_j(x)=tx+\sum_{s=1}^D\mu^s c_{j,s}x^{s+1}
       \quad(1\le j\le n),\qquad \psi_{n+1}=\phi .
\]
On composing the product in \eqref{b:cancel} on the left by
\(H_\phi^{-1}\), we are left with
\[
 B_\mu=\Xi_{\beta_{n+1},\mu}
        \prod_{j=n,\ldots,1}
        \big(V_{\psi_j-t\,{\rm id}}M\Xi_{\beta_j,\mu}\big).
\]
In particular the last distortion remains. Hold the parameters
and coefficients fixed. The analytic germs satisfy
\(B_\mu(z)=\mu^{-1}B_1(\mu z)\) and \(B_0={\rm id}\).

After cancelling through order \(s-1\), set all as yet undetermined
coefficients to zero. Write
\[
 B_\mu(z)=z+\mu^s Y(z)+O(\mu^{s+1}).
\]
Then \(Y\) is homogeneous of degree \(s+1\) and
\(\operatorname{div}Y=0\), by the scaling identity and
\(\det DB_\mu=1\). Euler's identity gives
\(Y=X_{(yY_1-xY_2)/(s+2)}\). Inserting the order \(s\) corrections
changes the coefficient by
\[
 \sum_{j=1}^n c_{j,s}M^{-j}e_2(a_jz)^{s+1}
  = X_{-\sum_j c_{j,s}(a_jz)^{s+2}/(s+2)} .
\]
Indeed \(j\) copies of \(M\) have acted at evaluation and
\(M^{n-j}=M^{-j}\) acts on the increment. We must solve
\begin{equation}\label{b:powers}
 \sum_{j=1}^n c_{j,s}(a_jz)^{s+2}=yY_1-xY_2 .
\end{equation}

For \(d=s+2\) the first \(d+1\) powers already give a basis by
the Vandermonde determinant. To exhibit a bounded real right inverse,
put \(q=n/2=3004\), \(X=x\), \(Y'=(y-\cos\theta\,x)/\sin\theta\),
and \(Z=X+{\rm i}Y'\). Expand the right side as
\(\sum_{l=0}^d p_l Z^l\overline Z^{\,d-l}\). We may take
\begin{equation}\label{b:inverse}
 c_{j,s}=\frac{2^d}{q}\sum_{l=0}^d
        \frac{p_l}{\binom dl}\exp(-{\rm i}(d-2l)j\theta)
       \quad(1\le j\le q),\qquad c_{j,s}=0\quad(j>q).
\end{equation}
These are real since \(p_{d-l}=\overline{p_l}\).
In \(a_jz=X\cos(j\theta)+Y'\sin(j\theta)\), the coefficients
of \(Z,\overline Z\) are \(e^{-{\rm i}j\theta}/2\) and
\(e^{{\rm i}j\theta}/2\). As \(e^{2{\rm i}\theta}\) has order
\(q\) and \(d\le3002<q\), summation in \(j\) selects precisely
the required coefficient of each monomial. Moreover
\(\sum_j|c_{j,s}|\le2^d\sum_l|p_l|\). Taking finite Taylor
coefficients and applying \eqref{b:inverse} successively gives
polynomials in the bounded parameters \(\beta_j\). These can
depend on \(\tau\) when substituted in the answer, since we take
no derivatives in them.

At \(\mu=0\) all intermediate images in the reduced product are
linear images of the fixed ball. The number of factors is fixed
and the coefficients are bounded. Thus for small \(\mu\) all
denominators stay away from zero on that ball, the intermediate
images stay bounded and Taylor's remainder is uniform in \(C^9\).
Composing on the left with \(H_\phi\) costs only its uniform
\(C^{10}\) bound.
\end{proof}

\subsection{Stability under replacement}
Put \(N=(n+1)N_0\), still odd and satisfying \eqref{b:scales}.
We first determine \(N\) and the positions of all the entrances.
We then compute their \(\beta_i\) and solve \eqref{b:powers} within
each group of \(n+1\) passages. This order of choice is possible
because the length is independent of the coefficients.

Suppose a complete group gives a map \(G_i'\) within \(\delta\)
of \(H_{\phi_i}\) in \(C^6\), where \(N_0\delta=o(1)\). Take a
slightly enlarged disc with a further fixed margin, a ball containing
all its images under the ideal prefixes, and a larger ball for the
intermediate images in Lemma~\ref{b:eliminate}. In the coordinates
of the ideal prefixes,
\[
 E_i=P_i^{-1}G_i'P_{i-1}={\rm id}+O_{C^6}(\delta)
\]
by the seventh derivative bounds. The displacement of any \(j\)-step
product of these near-identity factors is at most \(Cj\delta\), so
the margin suffices. Its first variation is at most
\((1+C\delta)^j\). At higher orders every inhomogeneous term
contains a derivative of \(E_i\) of order at least two, hence costs
\(O(\delta)\) times bounded lower variations. Summing inductively
and composing back with \(P_j\) gives
\begin{equation}\label{b:stability}
 \|G_j'\cdots G_1'-P_j\|_{C^6}\le Cj\delta,\qquad 1\le j\le N_0 .
\end{equation}
Within a group, fixed length suffices to control the propagation
of \(C^7\) errors. The balls here concern the input and output
of each complete \(H_\psi\Xi\). During a passage the rescaled
vertical coordinate just before the shear can be unbounded. We
shall control that point in the original coordinates.

\section{The comparison map and its enclosing curves}\label{b:model}

For the fixed map \(G\) in Lemma~\ref{b:word} we use the model
of Berger and Turaev~\cite[Section~3]{BT19} with four boundary components.
The finite-time comparison in Section~\ref{b:finite} does not
require the restoration of heteroclinic connections treated in
Section~5 of that paper and its corrigendum.
We will use a frame on the island in
which the derivative is constant up to sign, a flow on its exterior,
and a twist supported farther out.

\subsection{The island}
On the flat torus \(\mathbb R^2/\mathbb Z^2\) take
\[
 A=\begin{pmatrix}13&8\\8&5\end{pmatrix},\qquad
 \Lambda_A=9+4\sqrt5,\qquad \chi_A=\log\Lambda_A .
\]
The matrix has determinant one and is the identity modulo two,
so it fixes the four half-lattice points. At each point use the
same positively oriented orthonormal eigenbasis, expanding direction
first. In the corresponding coordinates put
\[
 (X,Y)=\sqrt{2t}(\cos\theta,\sin\theta),\qquad
 dX\wedge dY=dt\wedge d\theta .
\]
Remove the four points and add the circles \(t=0\) with the smooth
structure given by \((t,\theta)\). Near each circle the map is
the time-\(\chi_A\) map of
\begin{equation}\label{b:collar}
 \dot t=2t\cos2\theta,\qquad \dot\theta=-\sin2\theta ,
\end{equation}
as follows from \(\dot X=X,\ \dot Y=-Y\). The involution
\(z\mapsto-z\) translates the boundary angles by \(\pi\) and acts
freely on the resulting surface. The oriented quotient has four
boundary circles and area \(1/2\).

Here is a planar realisation, including the smooth structure at
the circles. In the original translation coordinates \((u,v)\)
the triple
\[
 P=\cos(2\pi u),\qquad Q'=\cos(2\pi v),\qquad
 R'=\sin(2\pi u)\sin(2\pi v)
\]
separates the orbits of the involution. Its image satisfies
\[
 |P|,|Q'|\le1,\qquad (R')^2=(1-P^2)(1-(Q')^2).
\]
Each ray from the origin meets this surface once. Along the ray
the left side increases weakly and the right side decreases weakly
until one of \(|P|,|Q'|\) reaches one, with the vertical axis
immediate. Away from the four corners the parametrisation has
rank two and the radial derivative of the defining difference is
\[
 2\big((R')^2+P^2(1-(Q')^2)+(Q')^2(1-P^2)\big)>0 .
\]
Thus radial projection identifies the regular quotient smoothly
with the sphere minus four points.

At a corner \((\epsilon_1,\epsilon_2,0)\) use projective coordinates
on the sphere given by
\[
 \frac{(\epsilon_1P-\epsilon_2Q',\,\epsilon_1\epsilon_2R')}
      {\epsilon_1P+\epsilon_2Q'} .
\]
For a displacement \(\sqrt{2t}(\cos\vartheta,\sin\vartheta)\)
in the translation axes these equal
\[
 2\pi^2t(-\cos2\vartheta,\sin2\vartheta)+O(t^2).
\]
All terms are smooth in \(t,\vartheta\bmod\pi\) by even total
degree. The polar radius of the pair has one-sided derivative
\(2\pi^2\) in \(t\) at zero, and its angle there is a circle
diffeomorphism. Passing to the eigenbasis merely changes the
angular origin. Hence the correspondence extends smoothly and
invertibly when both sides acquire their boundary circles.
Reparametrise the polar radius in four disjoint small collars by
smooth increasing diffeomorphisms carrying zero to a small positive
radius and equal to the identity farther out. We obtain a sphere
with four open discs removed. Stereographic projection from inside
a hole, a reflection if needed and a scaling give an oriented
planar domain of area \(1/2\).

We arrange exact area coordinates in each collar. Let \(s\) be
arclength along the positively oriented boundary, the domain on
the left. Integrating the area density along the inward normal
gives a signed transverse coordinate \(r\), with area
\(ds\wedge dr\). Choose a circle diffeomorphism \(g\) with \(g'<0\)
on the quotient angle circle and prescribe
\[
 s=g(\theta),\qquad r=-t/g'(\theta),\qquad
 ds\wedge dr=dt\wedge d\theta .
\]
This prescription extends across \(t=0\). To install it, compare
it with the diffeomorphism just constructed. The difference of
the two collar germs preserves the boundary orientation. Its
boundary map can be joined to the identity by linear interpolation
of lifts. After this adjustment the germ \((S,H)\) fixes the
boundary pointwise. The family
\((S(s,ar),H(s,ar)/a)\) extends at \(a=0\) to
\((s,H_r(s,0)r)\), whose positive multiplier can be joined to one.
Cut off the velocities of these isotopies on slightly wider collars
and integrate them. The resulting diffeomorphism has the prescribed
germs on smaller collars.

The two area forms \(\Omega_0,\Omega_1\) on the same domain now
agree near the boundary and have equal integral. Their difference
has a compactly supported primitive in the interior. Indeed, split
the difference among coordinate rectangles and transfer integrals
along a tree of overlaps by adding and subtracting unit-integral
forms in the overlaps, leaving each piece of integral zero.
For a piece \(f\,dx\wedge dy\), let \(b(y)=\int f(x,y)\,dx\) and
take an interior bump \(\chi_0(x)\) of integral one. A compactly
supported primitive is
\[
 \left(\int_{-\infty}^x(f(u,y)-\chi_0(u)b(y))\,du\right)dy
       -\chi_0(x)\left(\int_{-\infty}^y b(v)\,dv\right)dx .
\]
Sum the primitives to get \(d\zeta=\Omega_1-\Omega_0\). The flow
in \(a\) of the field defined by
\(\iota_{X_a}((1-a)\Omega_0+a\Omega_1)=-\zeta\) pulls the
interpolated form back to \(\Omega_0\). This corrects area while
fixing the collars.

\subsection{Exterior and frames}
On the complementary side \(t<0\) of each circle, cut off the
Hamiltonian \(t\sin2\theta\) of \eqref{b:collar} in \(t\), leaving
it unchanged near zero. Use its time-\(\chi_A\) map, and the
identity beyond its support. The two maps agree as time maps of
one smooth field in a sufficiently small two-sided collar. We
obtain a smooth compactly supported area-preserving plane map.
Conjugate by a similarity shrinking its support into the disc of
radius \(1/4\). Denote the interior of the four-boundary domain
after shrinking by \(I\). Its area is fixed and positive.

In the annulus \(1/2<|z|<3/4\) add a radial twist. Here angles
are in turns, \(\theta\in\mathbb R/\mathbb Z\), and
\(I_0'=|z|^2/2\). On a fixed closed strip strictly inside the
annulus take
\[
 (\theta,I_0')\longmapsto
 (\theta+\gamma+I_0'-I_*,I_0'),\qquad \gamma=(\sqrt5-1)/2,
\]
where \(I_*\) is the central action. Cut the twist angle smoothly
to zero on a wider strip inside the annulus. This gives our map
\(G\). There is a compactly supported smooth plane field
\(X_{\rm ext}\) such that on \(\mathbb R^2\setminus I\)
\begin{equation}\label{b:exterior}
 G=\mathrm{Fl}_{X_{\rm ext}}^1,\qquad
 DG\,X_{\rm ext}=X_{\rm ext}\circ G .
\end{equation}
Push forward the cut-off fields multiplied by \(\chi_A\), extend
them into the \(t>0\) collars and cut them off there. Add the
rotation field with angular speed \(2\pi\) times the twist in
turns. The supports are disjoint and the flow preserves the
boundary components. Differentiating commutation with the flow
gives the second identity. We use the extension inside \(I\)
only for smooth bounds on the field.

Put \(d(z)=\operatorname{dist}(z,\partial I)\). On \(I\) let
\(B(z)\) be the derivative of a local lift back to the punctured
torus in the original translation frame. Changing lift changes
its sign. At each hole \(t\asymp d(z)\), so the square-root
coordinates, followed by the same fixed rotation at every hole,
give
\begin{equation}\label{b:frame}
\begin{gathered}
 \|B(z)^{\pm1}\|\le C d(z)^{-1/2},\qquad
 \|DB(z)\|\le C d(z)^{-3/2},\\
 B(Gz)DG(z)B(z)^{-1}=\pm A,\qquad
 |\{d(z)<a\}|\le Ca\quad(0<a\ll1).
\end{gathered}
\end{equation}
The absolute Jacobian of the lift is a fixed positive constant,
which gives the inverse estimate. The area estimate uses both
sides of each of the finitely many smooth curves.

\subsection{An invariant graph for a nearby embedding}\label{b:curve}
Let \(G'\) be an area-preserving embedding on a disc slightly larger
than the unit disc, sufficiently close to \(G\) in \(C^6\) on
the twist strip and its neighbourhood. We claim that \(G'\) has
an invariant Jordan curve in the annulus surrounding the disc of
radius \(1/3\). We give the details of the intersection condition
and the change of coordinates in Herman's theorem as stated in
the preprint version of \cite[Section~3.6, p.~68, (3.53)--(3.55)]{LMS}.

First work in the plane. Every essential simple closed curve in
the strip winds once about zero, up to orientation. Its image
does too, since the straight homotopy between the images under
\(G\) and \(G'\) avoids zero. If these curves were disjoint,
their bounded Jordan domains would be strictly nested. The
original closed Jordan disc lies in the domain of the embedding,
which takes it onto the closed disc bounded by the image curve.
Their areas are equal, contradicting strict nesting.

Fix \(\delta>0\) so that \(|I_0'-I_*|\le 3\delta\) lies strictly
inside the strip where the twist has the displayed linear form.
Write \(u,v\) for the errors in its two components, with a close
angular lift. On this wider strip use the change
\[
 \mathcal Y(\theta,I_0')=(\theta,y),\qquad y=I_0'-I_*+u(\theta,I_0').
\]
It is a diffeomorphism onto its image, close to the translation
in action. The inverse image of \(|y|\le\delta\) and its image
under \(G'\) lie in the wider strip. The conjugate is a cylinder
embedding from \(\mathbb R/\mathbb Z\times[-\delta,\delta]\)
into \(\mathbb R/\mathbb Z\times\mathbb R\) of the form
\[
 (\theta,y)\longmapsto(\theta+\gamma+y,y+\varphi(\theta,y)),
 \qquad
 \varphi=(v+u\circ G'-u)\circ\mathcal Y^{-1}.
\]
The intersection property just proved passes to this embedding
by conjugacy, independently of the Jacobian of \(\mathcal Y\).
Indeed the inverse image of an essential circle is still essential,
and both it and its image lie in the strip where \(\mathcal Y\)
is one-to-one.

One may use \(\Gamma=1/3\) in
\(\inf_{q\ge1,\,m\in\mathbb Z}q|q\gamma-m|\ge\Gamma\).
For \(m\) nearest to \(q\gamma\), the product of \(q\gamma-m\)
and its algebraic conjugate is a nonzero integer, and the conjugate
has modulus at most \(\sqrt5 q+1/2<3q\).
The function \(\varphi\) is \(C^4\) and, for sufficient closeness,
\[
 M_\varphi=\max_{1\le i+j\le4}
  \|\partial_y^i\partial_\theta^j\varphi\|_\infty
       \le c_1\Gamma^2
\]
with the constant of the cited theorem for the fixed strip.
It gives an invariant graph \(y=\psi(\theta)\) in \(W^{3,2}\)
with \(\|\psi\|_{W^{3,2}}\le C_2\Gamma^{-1}M_\varphi\), on
which the angular map is a \(C^1\) circle diffeomorphism of
rotation number \(\gamma\). Transforming back gives the required
curve. To relate this statement to Herman's translated curve
theorem \cite[Ch.~VII, Theorem~11.3]{Her86}, recall that the
image of the graph there is a constant vertical translate of the
graph. Two such graphs can meet only if the translation is zero,
which follows here from the intersection property.
The closed interior disc \(D'\) of the curve in the plane satisfies
\(G'D'=D'\) and \(I\Subset D'\subset\mathbb D\).

\section{The physical homoclinic passage}\label{b:passage}

In the area-preserving setting of \cite[Lemma~6, (5.2)]{GTS07},
rescaling the first return near a homoclinic tangency of finite
order gives a polynomial H\'enon-like map to leading order.
For a homoclinic band, Berger and
Turaev~\cite[Lemma~6.1 and Sections~6.3--6.5]{BT19} rescale
successive passages to realise products of H\'enon-like maps
interspersed with maps close to the identity. We adapt their
rescaling to a time step \(\tau\) tending to zero. Keeping the
transverse distortion explicit in \eqref{b:shear} lets us cancel
it by Lemma~\ref{b:eliminate} to the order needed in
Section~\ref{b:analytic}.

\subsection{A saddle chart and the outer flight}
In physical coordinates \((X,Y)\) put \(s=X^2+Y^2\) and take
\begin{equation}\label{b:ham}
 \mathcal H=(1-s)^2e^{-s}\left((Y^2-X^2)/2+8X^4\right),\qquad
 (\dot X,\dot Y)=(\mathcal H_Y,-\mathcal H_X).
\end{equation}
The field vanishes on the unit circle. It and its derivatives
of every fixed order are bounded on each fixed complex strip
\(\max(|\operatorname{Im}X|,|\operatorname{Im}Y|)<w\).
For \(\tau\le b_\rho\varepsilon\), with \(b_\rho>0\) sufficiently
small, the time-\(\tau\) map \(f_0\) and its inverse are holomorphic
on the strip of width \(\rho+3\) and each is within
\(\varepsilon/8\) of the identity there. This follows by Picard
iteration on a slightly wider strip. The origin is a hyperbolic
saddle with right homoclinic loop
\[
 Y=\pm X\sqrt{1-16X^2},\qquad 0\le X\le 1/4 .
\]
At the turning point \(\mathcal H_X\ne0\).

We use a fixed analytic symplectic chart
\(\chi\colon(x,y)\mapsto(X,Y)\) in which
\(\mathcal H\circ\chi=h(xy)\), \(h'(0)=-1\). To construct it put
\[
 (u,v)=\frac{(1-s)e^{-s/2}}{\sqrt2}
  \big(X\sqrt{1-16X^2}-Y,\,X\sqrt{1-16X^2}+Y\big).
\]
Then \(\mathcal H=-uv\) and physical area is
\(j(u,v)\,du\wedge dv\) with \(j(0,0)=1\).
Let \(t=uv\) and let \(j_0(t)\) collect the diagonal terms
\(u^nv^n\) of \(j\). Solve
\((u\partial_u-v\partial_v)b=j/j_0-1\) with zero diagonal
coefficients. The right side has zero diagonal, and division by
the nonzero integer differences of exponents preserves convergence
on a smaller neighbourhood. Take
\[
 x=u e^b,\qquad y=v e^{-b}\frac{\int_0^t j_0(r)\,dr}{t}.
\]
The change multiplying by \(e^{\pm b}\) has Jacobian \(j/j_0\)
and preserves \(t\). The remaining change has Jacobian \(j_0\).
Now \(xy=\int_0^t j_0(r)\,dr\), giving \(h\) by inversion.
In the saddle box and its neighbourhood the reference step is
\begin{equation}\label{b:saddle}
 \begin{aligned}
 T_0=\chi^{-1}f_0\chi\colon(x,y)&\longmapsto
       (x\Lambda(xy),y/\Lambda(xy)),\\
 \Lambda(t)&=e^{\tau h'(t)},\qquad \lambda_s=\Lambda(0)=e^{-\tau}.
 \end{aligned}
\end{equation}
Thus \(\lambda_s^k=\ell\). We reserve \(\lambda\) for the field
amplitude of Section~\ref{sec:window}.

Choose a small fixed box \(U=[-a,a]^2\) with
\(\chi U\subset B(0,1/3)\). The right loop leaves at \((0,a)\)
and re-enters at \((a,0)\) after a fixed time \(T_*>0\).
To compute this time set
\[
 X=(4\cosh w)^{-1},\qquad Y=-X\tanh w,\qquad
 s(w)=(1-\tanh^4w)/16 .
\]
Along the loop \(X_w=Y\), \(Y_w=X-32X^3\). With zero time at
the turn, physical time and its asymptotic shift are
\[
 t_{\rm ph}(w)=\int_0^w\frac{e^{s(v)}}{(1-s(v))^2}\,dv,\qquad
 B_*=\int_0^\infty\left(\frac{e^{s(v)}}{(1-s(v))^2}-1\right)dv .
\]
The integrand in the latter integral decays as \(O(e^{-2v})\).
Hence \(t_{\rm ph}(w)=w\pm B_*+o(1)\) as \(w\to\pm\infty\).
Since \(b(0,0)=0\), the outgoing tail has \(y\sim e^w/\sqrt2\)
and the incoming tail has \(x\sim e^{-w}/\sqrt2\).
The continuous flow gives \(\dot y=y\) and \(\dot x=-x\) on
the respective axes. Thus \(y e^{-t_{\rm ph}}\) on the outgoing
branch and \(x e^{t_{\rm ph}}\) on the incoming branch are both
identically \(e^{B_*}/\sqrt2\). We obtain
\begin{equation}\label{b:flight}
 T_*=2B_*-\log(2a^2),\quad
 L_*=\left\lceil\frac{T_*}{b_\rho\varepsilon}\right\rceil,\quad
 \tau=T_*/L_*,\quad m_0=L_*+1 .
\end{equation}

Choose \(k,\ell,\mu,M_c\) and the odd number \(N\) as in
\eqref{b:scales} and Lemmas~\ref{b:word}--\ref{b:eliminate}.
Number the windows cyclically from \(1\) to \(N\). Set
\[
 \sigma_i=\tfrac14+(i-1/2)/(2N),\qquad
 y_i=a e^{-\sigma_i\tau},\qquad x_i=a e^{-(1-\sigma_i)\tau}.
\]
Starting at \((0,y_i)\), \(m_0\) steps give exactly \((x_i,0)\).
The outer map \(T_1=\chi^{-1}f_0^{m_0}\chi\) has flight time
\(T_*+\tau\), so all fixed-order derivatives are uniformly bounded
on a fixed neighbourhood of \((0,a)\). Put \(c_0=a^2 e^{-\tau}\),
so that \(x_i y_i=c_0\).

Write \(T_1(x,y)=(U_1,V_1)\). Conservation of energy and local
injectivity of \(h\) give \(U_1V_1=xy\). Since \(y,U_1\) stay
away from zero, taking determinants gives
\[
 1=(x\partial_x U_1-y\partial_y U_1)/U_1 .
\]
Hence \(yU_1\) is annihilated by \(x\partial_x-y\partial_y\)
and depends only on \(xy\) in a product neighbourhood in
\((xy,y)\). Changing the initial clock by \(\log(y/a)\) on
the axis multiplies the final stable coordinate by \(a/y\).
Consequently
\begin{equation}\label{b:outer}
 T_1(x,y)=\left(\frac{q_\tau(xy)}y,\frac{xy^2}{q_\tau(xy)}\right),
 \qquad q_\tau(0)=c_0,\qquad u(y):=U_1(0,y)=c_0/y .
\end{equation}
One can read \(q_\tau\) on the line \(y=a\). It is analytic,
bounded away from zero with uniform fixed-order bounds on a small
fixed interval. In fact \(q_\tau(t)=q_0(t)e^{\tau h'(t)}\),
where \(q_0\) corresponds to time \(T_*\). Ending the flight
one step earlier would give \(a^2/y_i=e^\tau x_i>a\), missing the
designated centre by order \(\tau\).

\subsection{Separation of the stations}
The entrance centres are at least \(c\tau/N\) apart, as are the
exit centres. Each entrance lies at distance at least \(c\tau\)
from both \(\partial U\) and \(T_0(U)\), since its inverse under
\(T_0\) has horizontal coordinate \(ae^{\sigma_i\tau}\).
At step \(l=1,\ldots,m_0-1\) from the \(i\)th exit the external
clock is \((l-\sigma_i)\tau\), between \(\tau/4\) and
\(T_*-\tau/4\). These points are at least \(c\tau\) from the
closed box in physical space. Indeed the two crossings are
transverse, and for small fixed \(a\) the middle compact arc
stays away from the box. The chart changes the local separations
by bounded factors.

Since \(N\mu/\tau\le C\tau^{3\alpha/16}\to0\), entrance
neighbourhoods of any fixed multiple of \(\mu\) are disjoint
and avoid \(T_0(U)\). From such exit neighbourhoods the
displacements from the reference flight remain \(O(\mu)\) at
each step by bounded total flow time. We can therefore choose
first the fixed balls in the normalised variables, then the
radius at the exits, then sufficiently wide entrance regions on
which the corrections will be exact, leaving a further margin
for their cutoffs.

\subsection{Equal area scales at entrance and exit}
Write \(b_i=u'(y_i)=-x_i/y_i\). In this subsection \(a_i\)
denotes a scalar. Solve
\[
 b_iR_{i-1}R_i=-1,\qquad R_i>0,\qquad
 a_i=b_i R_{i-1}=-1/R_i .
\]
The homogeneous system for the logarithms alternates signs round
an odd cycle, so the solution is unique. Substitution using
\(-\log|b_i|=(1-2\sigma_i)\tau\) gives
\begin{equation}\label{b:cyclic}
 \log R_i=\frac{\tau}{2}
       \left({\bf1}_{\{i\ {\rm odd}\}}-\frac{i}{N}\right),
 \qquad 1\le i\le N,\qquad R_0=R_N=1 .
\end{equation}
Thus \(R_i=1+O(\tau)\), \(a_i=-1+O(\tau)\) uniformly.
For \(j=i+1\) use the charts
\begin{equation}\label{b:charts}
 \begin{aligned}
 Q_i(X',Y')&=(x_i+\mu a_iX',\,\ell(y_j+\mu R_iY')),\\
 \widetilde Q_j(U',V')&=(\ell(x_i+\mu a_i U'),\, y_j+\mu R_i V').
 \end{aligned}
\end{equation}
Both determinants are \(-J=-\ell\mu^2\). The physical entrance
chart is \(\mathcal Q_i=\chi Q_i\). The \(k\) saddle iterates
from entrance \(i\) lead to exit \(j\). The outer flight then
lands at entrance \(j\).

Inserting \eqref{b:charts} into \eqref{b:outer} and using
\(a_j=b_j R_i,\ a_i=b_j R_j\) gives on the fixed balls
\begin{equation}\label{b:distortion}
 \begin{aligned}
 Q_j^{-1}T_1\widetilde Q_j(U',V')
   &=\left(W_i(V'),C_i(V')-\frac{U'}{W_i'(V')}\right)
      +O_{C^9}(\ell/\mu),\\
 W_i(v)&=\frac{u(y_j+\mu R_i v)-x_j}{\mu a_j}
       =\frac{v}{1+\mu\beta_i v},\qquad \beta_i=\frac{R_i}{y_j},\\
 C_i(v)&=\frac{x_i(y_j+\mu R_i v)^2/c_0-y_{j+1}}{\mu R_j}.
 \end{aligned}
\end{equation}
Indeed put \(\xi=x_i+\mu a_iU'\), \(\eta=y_j+\mu R_iV'\),
\(t'=\ell\xi\eta\), and extend
\(q_\tau^{[1]}(t)=(q_\tau(t)-c_0)/t\) through zero. The remainder
in the first line is exactly
\begin{equation}\label{b:outererror}
 \left(\frac{\ell\xi q_\tau^{[1]}(t')}{\mu a_j},
   -\frac{\ell\xi^2\eta^3 q_\tau^{[1]}(t')}
         {\mu R_j c_0 q_\tau(t')}\right).
\end{equation}
The division by \(\ell\) in the second component has already
been made. The derivatives of \(C_i\) of positive order are bounded
and \(W_i'\) is uniformly close to one. The constant in \(C_i\)
requires care at both ends of the list. The logarithms of the
\(y_i\) are equally spaced up to the cyclic jump, giving
\begin{equation}\label{b:ends}
 \mu R_j C_i(0)=\frac{y_j^2}{y_i}-y_{j+1}=
 \begin{cases}
  y_2(e^{\tau/2}-1),&j=1,\\
  0,&2\le j<N,\\
  y_1(e^{-\tau/2}-1),&j=N.
 \end{cases}
\end{equation}
The two constants can be of order \(\tau/\mu\) after rescaling,
but correspond to vertical displacements \(O(\ell\tau)\) in
the saddle chart. More explicitly, the coefficient of \(U'\)
in the leading second component is
\[
 \frac{a_i(y_j+\mu R_iV')^2}{R_j c_0}
 =-\left(1+\frac{\mu R_i}{y_j}V'\right)^2
 =-\frac{1}{W_i'(V')}.
\]
Thus neither of the cyclic jumps enters this coefficient.

We can see explicitly why the last distortion in
Lemma~\ref{b:eliminate} matters. Formula \eqref{b:cyclic} gives
\begin{equation}\label{b:beta}
 \beta_i=\begin{cases}
 \beta_+,&i<N,\ i\ {\rm odd},\\
 \beta_-,&i\ {\rm even}\ \text{or }i=N ,
 \end{cases}
 \qquad
 \beta_-=\frac{e^{(1/4+1/(4N))\tau}}a,\qquad
 \beta_+=e^{\tau/2}\beta_- .
\end{equation}
In each group of \(6009\) passages the first \(n=6008\)
coefficients alternate. Write \(\widetilde\beta_j\) for the
coefficients within this group and use the rows
\(d_j=e_1^{\mathsf T}M^j\) of the elimination proof.
Before inserting the polynomial corrections, the first variation
of \(B_\mu\) is the Hamiltonian field of
\[
 \sum_{j=1}^{n+1}\widetilde\beta_j
               (d_{j-1}z)(d_jz)^2 .
\]
Indeed \(\Xi_{\beta,\mu}={\rm id}+\mu\beta X_{xy^2}+O(\mu^2)\)
and the linear maps to the right and left of this variation
are \(M^{j-1}\) and \(M^{-(j-1)}\), respectively. The first
\(n\) terms cancel in pairs spaced by \(n/2\), since this spacing
is even and reverses the sign of the cubic. The last term is
\(\widetilde\beta_{n+1}xy^2\). Thus the first right side in
\eqref{b:powers} is \(3\widetilde\beta_{n+1}xy^2\). Dropping
the last distortion would leave an error of order \(\mu\)
at any given point with \(xy\ne0\).

\subsection{The required shear}
All \(\beta_i\) lie in a fixed compact interval. We can now
choose the functions \(\psi_i\) of Lemma~\ref{b:eliminate}
for all the groups. For the landing at \(j=i+1\) define
\[
 L_i(\xi)=\psi_i(\xi)-C_i(W_i^{-1}(\xi)),\qquad
 P_j^{\rm loc}(x)=\mu R_j L_i\left(\frac{x-x_j}{\mu a_j}\right).
\]
After \eqref{b:distortion} apply the shear
\((x,y)\mapsto(x,y+\ell P_j^{\rm loc}(x))\) in the saddle chart.
In normalised coordinates the result, up to \(O_{C^8}(\ell/\mu)\),
is
\begin{equation}\label{b:shear}
 \left(W_i(V'),-\frac{U'}{W_i'(V')}+\psi_i(W_i(V'))\right)
                =H_{\psi_i}\Xi_{\beta_i,\mu}(U',V').
\end{equation}
Only positive-order derivatives of \(L_i\) enter the propagation
of the horizontal error. Although the uncorrected normalised
height can be \(O(\tau/\mu)\), its saddle coordinate is
\(O(\ell)\). The region of exact correction can include this
point with a margin of a fixed multiple of \(\mu\). The inverses
\(W_i^{-1}\) exist on any required fixed enlarged interval for
small \(\tau\).

\section{A single analytic step and its return}\label{b:analytic}

\subsection{Local corrections in physical coordinates}
Choose cutoffs \(\zeta_j\) equal to one on the entrance regions
of exact correction and supported in slightly larger disjoint
windows. In the saddle chart these are translates of a fixed
shape at scale \(\mu\). Express
\[
 -\zeta_j(x,y)\int_{x_j}^x P_j^{\rm loc}(t)\,dt
\]
in physical coordinates by composing with \(\chi^{-1}\), extend
by zero and sum over \(j\) to obtain \(B_\tau\). By
\eqref{b:distortion} and \eqref{b:ends}, for each fixed integer
\(l\ge0\) we have, with the first bound on \(|x-x_j|\le C\mu\)
for fixed \(C\) large enough to cover the cutoff support,
\begin{equation}\label{b:cutoff}
 |(P_j^{\rm loc})^{(l)}|\le C_l\tau\mu^{-l},\qquad
 \|D^l B_\tau\|_\infty\le C_l\tau\mu^{1-l}.
\end{equation}
The integration length is \(O(\mu)\) and disjointness removes
any factor \(N\). Where \(\zeta_j=1\) the Hamiltonian field in
the symplectic chart is exactly \((0,P_j^{\rm loc}(x))\).

For comparison on the real plane define the smooth map
\[
 f^\flat=\mathrm{Fl}_{X_{B_\tau}}^\ell\circ f_0 .
\]
On \(\chi U\) it equals \(f_0\), since the output of \(f_0\)
avoids the supports. From the exit regions the first \(m_0-1\)
outputs of the outer flight also avoid the supports and the
last lands well inside the designated region of exact correction.
The flow for time \(\ell\) stays there, its displacement being
\(O(\ell\tau)=o(\mu)\). Symplectic covariance of the Hamiltonian
flow thus gives precisely the shear used in \eqref{b:shear}.
We will compare this flow with a generating map directly in
physical coordinates. This avoids any transformation rule for a
type-two generating function under the nonlinear chart \(\chi\).

Set
\[
 \omega(u,P)=(1-u^2-P^2)^2e^{-(u^2+P^2)},\qquad b=B_\tau/\omega .
\]
Take the quotient near the support, where \(\omega\) is bounded
below, and extend by zero. Periodise \(b\) with fundamental
frequency \(0<\sigma<\pi/40\) small enough that a fixed real
region containing all the trajectories and a neighbourhood of
them lies inside one period cell. Denote the truncation to
\(|j|_1\le M_c\) in the basis \(e^{{\rm i}\sigma j\cdot(u,P)}\)
by \(b^{[M_c]}\). For \(r=\lceil23000/\alpha\rceil+100\),
\begin{equation}\label{b:truncate}
 \begin{aligned}
 \|b^{[M_c]}-b\|_{C^{14}}
   &\le C\tau\mu^{-r}M_c^{15-r}\\
   &\le C\tau^{r\alpha/4-14-15\alpha/2}\le C\tau^{5500}.
 \end{aligned}
\end{equation}
Indeed, integrate by parts \(r+1\) times in a largest frequency
component and use \eqref{b:cutoff}. There are \(O(l)\) modes
at order \(l\), so after fourteen derivatives the tail is bounded
by \(C\tau\mu^{-r}\sum_{l>M_c}l^{14-r}\). The net exponent in
\eqref{b:truncate} is at least \(5736+17.5\alpha\). The order
needed here is finite for each fixed \(\alpha\).

\subsection{The field and the physical map}
Use the real Fourier basis of Section~\ref{sec:window} for the
same period, including its constant mode. Choose \(\rho'>0\)
with \(\rho'/\sigma>2\rho+10\), and write \(\|\cdot\|_*\)
for the supremum through two derivatives on the strip of width
\(\rho'/\sigma\). With independent standard real Gaussians
\(\xi_j\) take
\begin{equation}\label{b:field}
 \begin{aligned}
 \Phi&=c_\rho\ell^2\sum_j e^{-3\rho'|j|_1}\xi_j e_j,\qquad
       \mathcal A=\{\|\Phi\|_*\le\ell^2\},\\
 W&=\omega(\ell b^{[M_c]}+\Phi),\qquad F=S_W\circ f_0 .
 \end{aligned}
\end{equation}
We use \eqref{w:gen} for \(S_W\). The series of absolute bounds
through each fixed derivative order has finite expectation on
this strip, by exponential decay. This gives almost sure uniform
convergence there. By taking \(c_\rho>0\) sufficiently small,
the expectation of \(\|\Phi\|_*\) is at most \(\ell^2/2\), and
Cauchy--Schwarz gives \(\|\Phi\|_*\le\ell^2\) whenever the
standard coordinates have square sum at most one. In particular
\(\Pr(\mathcal A)\ge1/2\). This symmetric convex ball and its
double are Borel, since the supremum can be read on a countable
dense set. We keep this one field throughout the orbit.

On the strip of width \(\rho+3\), for every field in
\(2\mathcal A\), the supremum of \(W\) through two derivatives
is at most
\[
 C_\rho\big(\ell(1+M_c)^4 e^{C_\rho M_c}+\ell^2\big)
     =o(\varepsilon).
\]
Here \(b\) is uniformly bounded on the real cell, the mask has
bounded derivatives on the strip and
\(M_c/(\tau k)\le\tau^{\alpha/2}\). In particular every Hessian
entry is smaller than \(1/8\). For a forward input the equation
\(P=v-W_u(u,P)\) is a contraction on the complex disc of radius
\(1/2\) about \(v\), and for an inverse input one similarly solves
\(u=U-W_P(u,P)\) about \(U\). The solutions are unique on the
real plane. Both maps are holomorphic on the strip of width
\(\rho+2\) with displacements \(o(\varepsilon)\). Composing with
\(f_0\) and using the inverse composition gives the first inequality
of \eqref{b:main}. The mask and its gradient vanish on the real
unit circle. Thus \(S_W\) and \(f_0\) fix the circle pointwise,
and their global real inverses and area preservation give a
diffeomorphism of \(\mathbb D\).

\subsection{The one-step comparison}
On the common real region and with fixed margins we have
\begin{equation}\label{b:step}
 \begin{aligned}
 \|F-f^\flat\|_{C^{10}}&\le C\ell\tau^{5000}=:\Delta,\\
 \|F-{\rm id}\|_{C^{10}}+\|f^\flat-{\rm id}\|_{C^{10}}&\le C\tau .
 \end{aligned}
\end{equation}
First, \eqref{b:truncate} and Cauchy bounds for the random term
give
\(\|W-\ell B_\tau\|_{C^{14}}\le C(\ell\tau^{5500}+\ell^2)\)
there. This comparison uses the original cell of \(b\).
The implicit denominators in \eqref{w:gen} stay away from zero.
Differentiating successively, with one spare derivative for changes
of argument, gives the same bound in \(C^{10}\) for
\(S_W-S_{\ell B_\tau}\).

Next put \(\bar B=\tau^{20}B_\tau\) and \(h_*=\ell\tau^{-20}\).
By \eqref{b:cutoff} and \(\mu\ge\tau^{5/4}\),
\(\|\bar B\|_{C^{14}}\le C\). For small \(|h|\), differentiating
the implicit and flow equations twice in \(h\) gives uniformly
bounded second derivatives in \(C^{10}\), and
\[
 S_{h\bar B}={\rm id}+hX_{\bar B}+O_{C^{10}}(h^2),\qquad
 \mathrm{Fl}_{X_{\bar B}}^h={\rm id}+hX_{\bar B}+O_{C^{10}}(h^2).
\]
At \(h=h_*\) the additional error is
\(O(\ell^2\tau^{-40})=o(\ell\tau^{5000})\), since \(\ell\)
decays faster than every power of \(\tau\). Composition with the
time-\(\tau\) map \(f_0\) gives both bounds in \eqref{b:step}.

\subsection{Solving across the saddle}
In the chart write \(\mathcal U=\chi^{-1}F\chi=(f,g)\).
It differs from \(T_0\) by \(O_{C^{10}}(\Delta)\) on \(U\).
We use this comparison on the original box only. Enlarging the
box by a fixed amount could include preimages of the correction
regions. Given a horizontal input \(x\) and a vertical output
\(Y'\), solve \(g(x,y)=Y'\) and set
\(\mathcal C(x,Y')=(f(x,y),y)\). Area preservation gives
\begin{equation}\label{b:crossder}
 D\mathcal C=\frac1{g_y}
       \begin{pmatrix}1&f_y\\-g_x&1\end{pmatrix}.
\end{equation}
For the reference map \(g_y=e^\tau+O(\tau a^2)\) and
\(|f_y|+|g_x|=O(\tau a^2)\). Its corresponding cross map has
derivative \(e^{-\tau}{\rm Id}+O(\tau a^2)\) by
\eqref{b:saddle}, and derivatives of orders two to nine are
\(O(\tau)\). We choose \(a\) initially small enough for its
maximum absolute row sum to be at most \(1-2c\tau\) and for
\(g_y\ge1+c\tau\) in the reference map. The values at \(y=\pm a\)
then cover the required interval with margin \(c\tau a\).
The actual cross map therefore exists on the same box, is
\(O_{C^8}(\Delta)\) from the reference one and has derivatives
of orders two to nine bounded by \(C\tau\). Its maximum absolute
row sum is at most \(1-c\tau\), and its displacement at zero is
\(O(\Delta)\ll\tau a\). Both cross maps take the box into itself.

Fix \(x_0,y_k\) and solve simultaneously, in the maximum norm,
\begin{equation}\label{b:cross}
 (x_{i+1},y_i)=\mathcal C(x_i,y_{i+1}),\qquad 0\le i<k .
\end{equation}
Reordering the right sides gives a contraction on
\(Z=(x_1,\ldots,x_k,y_0,\ldots,y_{k-1})\).
Including boundary data, each row reads at most two variables.
Its order-\(r\) derivative has at most \(2^r\) possibly nonzero
entries. In the maximum norm the multilinear bounds therefore
depend on \(r\) but are independent of \(k\).
The actual and reference solutions
differ by \(O(\Delta/\tau)\) in values. The norm \(Y_*\) of the
first variation in \((x_0,y_k)\) satisfies
\(Y_*\le(1-c\tau)\max(1,Y_*)\), hence \(Y_*\le1\).
In each higher variational equation the inhomogeneous terms
contain a cross-map derivative of order at least two and are
\(O(\tau)\) by induction. Dividing by the contraction gap \(c\tau\)
gives uniform bounds. At the respective solution points all
coefficients of orders one through eight differ by at most
\(C\Delta+C\tau\cdot O(\Delta/\tau)=O(\Delta)\). Differences
of lower variations in the inhomogeneous terms are multiplied
by derivatives of order at least two. More precisely, let \(e_r\)
be the sup norm of the difference of the order-\(r\) endpoint-data
derivatives of the two sequences. For \(1\le r\le8\), isolating
the linear term in the differentiated fixed point equation gives
\[
 e_r\le (1-c\tau)e_r+C_r\Delta+
              C_r\tau\sum_{1\le s<r}e_s .
\]
The empty sum is zero. Induction gives
\begin{equation}\label{b:crossbound}
 \|Z_F-Z_0\|_{C^8(x_0,y_k)}\le C\Delta/\tau .
\end{equation}

For the reference solution write \(v=y_0/\ell\). Conservation
of the product \(xy\) gives
\[
 v=y_k\left(\frac{\Lambda(\ell x_0v)}{\lambda_s}\right)^k,
 \qquad
 x_k/\ell=x_0\left(\frac{\Lambda(\ell x_0v)}{\lambda_s}\right)^k.
\]
The \(k\)th power here is \(1+O_{C^9}(k\ell)\) on fixed bounded
sets. The first right side has derivative \(O(k\ell)\) in \(v\),
giving a unique nearby solution with \(v\) close to \(y_k\).
Monotone contraction and expansion in \eqref{b:saddle} keep the
sequence in \(U\). Thus the reference map
\((x_0,y_k)\mapsto(x_k/\ell,y_0/\ell)\) differs from the
identity by \(O_{C^8}(k\ell)\), and \eqref{b:crossbound} costs
an additional \(O_{C^8}(\Delta/(\tau\ell))\) for \(F\).

The endpoints required in \eqref{b:charts} stay at distance
at least \(c\tau\) from the box edges. Both errors are \(o(\tau)\).
Varying \(y_k\) by \(\pm c'\tau\) about the prescribed \(y_0/\ell\)
for small fixed \(c'>0\) brackets this value in the second
component. Its derivative in \(y_k\) is close to one. Implicit
inversion now gives the \(k\)-step map at the specified initial
point, and rescaling the output by \eqref{b:charts} costs
\(O(1/\mu)\). We conclude that
\begin{equation}\label{b:innerstep}
 \widetilde Q_j^{-1}\chi^{-1}F^k\chi Q_i
   ={\rm id}+O_{C^7}\left(\frac{k\ell}{\mu}
                         +\frac{\Delta}{\tau\mu\ell}\right).
\end{equation}
In particular this solves the actual equations at every saddle
iterate, including the perturbation.

\subsection{Outer steps and the full return}
Compare \(F^{m_0}\) with \((f^\flat)^{m_0}\) in physical coordinates.
The first variation is bounded by \((1+C\tau)^{m_0}=O(1)\).
At higher orders each inhomogeneous term contains a derivative
of order at least two of a single step, bounded by \(C\tau\)
by \eqref{b:step}. Thus variations through order nine are uniformly
bounded. Writing each step as the identity plus a \(C^9\) term
of size \(O(\tau)\), the maximal difference \(e_l\) through order
eight at step \(l\) satisfies
\[
 e_{l+1}\le(1+C\tau)e_l+C\Delta,\qquad e_{m_0}\le C\Delta/\tau .
\]
The same bound in values keeps the actual trajectories inside the
common real region. At intermediate stations they are within
\(C\mu+o(\tau)\) of the reference arc, including the displacement
of the exit point.

The smooth comparison makes exactly one correction on this
flight. Apply the fixed chart inverse \(\chi^{-1}\) at the end
of the comparison, then the affine inverse \(Q_j^{-1}\), which
costs \(C/(\mu\ell)\). By \eqref{b:outererror} and \eqref{b:shear},
\begin{equation}\label{b:outerstep}
 Q_j^{-1}\chi^{-1}F^{m_0}\chi\widetilde Q_j
   =H_{\psi_i}\Xi_{\beta_i,\mu}
       +O_{C^8}\left(\frac{\ell}{\mu}
                     +\frac{\Delta}{\tau\mu\ell}\right).
\end{equation}
This map now has a uniform \(C^8\) bound in normalised variables.
In the smooth comparison, \(C_i(0)+L_i(0)=\psi_i(0)\) is
uniformly bounded, including at the two cyclic jumps. The change
of horizontal argument only affects \(L_i-L_i(0)\), whose
\(C^9\) norm is uniformly bounded on a fixed interval containing
the arguments. If \(\mathcal O_i\) and \(\mathcal I_i\) denote the left
sides of \eqref{b:outerstep} and \eqref{b:innerstep}, respectively,
then on the buffered balls
\[
 \|\mathcal O_i\circ\mathcal I_i-\mathcal O_i\|_{C^7}
 \le C\|\mathcal O_i\|_{C^8}\|\mathcal I_i-{\rm id}\|_{C^7}.
\]
This follows by integrating along the segment from \({\rm id}\)
to \(\mathcal I_i\). There is no further division by \(\ell\).

Since \(\Delta/(\tau\mu\ell)=O(\tau^{4999}/\mu)\), both errors
are \(O(\tau^{4500})\). In each fixed group \eqref{b:cancel}
gives a \(C^6\) error at most
\(C(\tau^{4500}+\mu^{3001})\le C\tau^{3000}\).
Fixed length controls the intermediate images inside the group.
By \eqref{b:stability} the accumulated error relative to the ideal
prefixes is bounded by \(C N_0\tau^{3000}\le
C\tau^{3000-\alpha/16}\). This preserves the fixed margins.
With \(\mathcal Q=\mathcal Q_1\), \eqref{b:prefix} gives the
area-preserving return embedding on a disc slightly larger than
the unit disc,
\begin{equation}\label{b:return}
 G_\tau=\mathcal Q^{-1}F^p\mathcal Q,\qquad
 \|G_\tau-G\|_{C^6}\le C\tau^{2000}.
\end{equation}
This real approximation holds for every accepted field. Up to
this point the return approximation works for any fixed target
of Lemma~\ref{b:word}.

\subsection{The base and all its translates}
For our particular \(G\), Section~\ref{b:curve} gives an invariant
disc \(D_\tau\) for \(G_\tau\) containing \(I\). Take any such
disc and put \(E=\mathcal Q D_\tau\). Then
\begin{equation}\label{b:tower}
 \begin{gathered}
 F^pE=E,\qquad |E|=J|D_\tau|\asymp J,\\
 E,FE,\ldots,F^{p-1}E\quad\text{are pairwise disjoint}.
 \end{gathered}
\end{equation}
Indeed all \(k\) saddle outputs lie within \(O(\Delta)\) of
\(T_0(U)\) in the chart, by \eqref{b:cross}, so they avoid all
entrance windows. The distance of each intermediate outer station
from the closed box is at least \mbox{\(c\tau-C\mu-o(\tau)>0\)}.
The final station of each flight is inside its assigned entrance
window by \eqref{b:charts}, \eqref{b:innerstep},
\eqref{b:outerstep} and the uniform bounds on the intermediate
images. Only the last flight lands back in the first window.
Thus \(E\cap F^l E=\varnothing\) for \(0<l<p\), and invertibility
gives disjointness.

Define
\[
 \mathcal T=\bigcup_{i=0}^{p-1}F^iE,\qquad
 K_F=\bigcap_{j\in\mathbb Z}F^{-j}\overline B(0,1/2).
\]
In fact \(\mathcal T\subset K_F\) for every such disc.
The saddle stations lie in \(\chi U\subset B(0,1/3)\), the
outer arc has \(X^2+Y^2\le1/16\), and all its intermediate
stations have the proximity just proved. Each landing returns
to the box. Invariance in \eqref{b:tower} repeats the entire
itinerary forwards and backwards. This inclusion uses all
physical iterates, which will also be the times in \(D_Q\).

\section{Expansion at the initial time scale}\label{b:finite}

We estimate the logarithmic norm integrated over the actual base.
The lower bound follows the expanding direction inside the model
island. For the matching upper bound we also need to control points
outside it, including points where the exterior flow is very slow.

\subsection{Expansion in the island}
Put \(a_*=\tau^{600}\), \(n_*=T/p\). From \eqref{b:scales},
\[
 \tau^{-2}\le p\le C\tau^{-2-17\alpha/16}\le C\tau^{-49/16},
 \qquad
 c\tau^{-496}\le n_*\le C\tau^{-498}.
\]
Indeed \(n_*=\lceil\tau^{-500}/p\rceil\) and
\(500-49/16>496\).
If \(z\in I\) and \(d(z)\ge a_*\), then \(d(Gz)\ge c a_*\)
by invariance of the boundary and the Lipschitz bound on \(G^{-1}\).
Equation \eqref{b:return} puts \(G_\tau z\) inside \(I\), with the
segment from \(Gz\) to \(G_\tau z\) at distance at least \(c a_*/2\)
from the boundary. Using one lift along this segment and
\eqref{b:frame} gives
\begin{equation}\label{b:closeframe}
 \min_{\pm}\|B(G_\tau z)DG_\tau(z)B(z)^{-1}\mp A\|
 \le C\tau^{2000}(a_*^{-2}+a_*^{-1})\le C\tau^{800}.
\end{equation}
Here the change in the terminal frame uses \(DB\), while the
difference of derivatives of the maps costs just the product of
the two frame bounds.

Remove from \(I\) the starting points for which some
\(G_\tau^j z\), \(0\le j\le n_*\), is within \(a_*\) of
\(\partial I\). The two-sided area bound of \eqref{b:frame} and
area preservation on \(D_\tau\) remove at most
\(C(n_*+1)a_*=O(\tau^{102})\). Denote what remains by
\(I_\tau^+\). The preceding one-step argument shows inductively
that these points stay in \(I\) for all \(n_*\) steps.

All entries of \(A\) are positive. For its positive unit eigenvector
\(e\) of eigenvalue \(\Lambda_A\), we have
\(\langle e,v\rangle\ge c|v|\) in the nonnegative quadrant.
After a possible change of overall sign, each matrix in
\eqref{b:closeframe} preserves this quadrant and increases the
projection on \(e\) by a factor at least
\(\Lambda_A-C\tau^{800}\), since \(A\) is symmetric. Choose the
same lift at each common endpoint of consecutive steps. Changing
signs then affects only the overall sign of the product. The norm
of the product in the frames is at most
\(C a_*^{-1}\|DG_\tau^{n_*}(z)\|\). Returning to physical
coordinates, put \(z'=G_\tau^{n_*}z\). The identity on the
invariant disc gives
\[
 DG_\tau^{n_*}(z)=
 D\mathcal Q^{-1}(\mathcal Q z')\,DF^T(\mathcal Q z)\,
 D\mathcal Q(z).
\]
All intermediate coordinate changes cancel. We use
\(\|D\mathcal Q\|\le C\mu\) and
\(\|D\mathcal Q^{-1}\|\le C/(\mu\ell)\) at the two endpoints.
Hence for \(z\in I_\tau^+\),
\begin{equation}\label{b:pointwise}
 \begin{aligned}
 \log\|DF^T(\mathcal Q z)\|
 &\ge n_*\log(\Lambda_A-C\tau^{800})+\log(ca_*\ell)\\
 &\ge n_*(\chi_A-C\tau^{494}).
 \end{aligned}
\end{equation}
Indeed \(\tau k=O(\tau^{-2})\), so after division by \(n_*\)
the endpoint cost is \(O(\tau^{494})\). The logarithmic norm is
nonnegative everywhere by area preservation. Since
\(|\det D\mathcal Q|=J\), we have
\begin{equation}\label{b:lower}
 H_Q(E):=\frac1Q\int_E\log\|DF^Q\|\,dz,\qquad
 H_T(E)\ge\frac Jp\big(|I|\chi_A-C\tau^{102}\big).
\end{equation}

\subsection{Shorter blocks and the exterior field}
For \(z\in D_\tau\) write \(h_l(z)=l^{-1}\log\|DG_\tau^l(z)\|\),
so \(0\le h_l\le C\). Take
\[
 r=\lfloor\tau^{-4}\rfloor,\qquad s_0=\tau^{20},\qquad
 \gamma_0=\tau^5,\qquad \delta_0=C\tau^{2000},\qquad X=X_{\rm ext},
\]
where \(\delta_0\) bounds the error in \eqref{b:return}.
In the fixed model disc set
\[
 U_0=\{d<a_*\}\ \cup\
       \{\,|X|\le2s_0,\ \|DX\|>\gamma_0\,\}.
\]
The second set has area at most \(Cs_0/\gamma_0^2\). To see this,
cover the disc by squares of side \(c\gamma_0\). On each square
meeting the set, at least one component derivative has modulus
greater than \(\gamma_0/2\) at some point. For small fixed \(c\),
boundedness of \(D^2X\) gives constant sign and modulus at least
\(\gamma_0/4\) throughout the square. On each line parallel to
the corresponding axis, the component lies in \([-2s_0,2s_0]\)
on a set of length at most \(Cs_0/\gamma_0\). This costs \(Cs_0\)
in area per square, with \(O(\gamma_0^{-2})\) squares.

Discard starting points with \(z_i=G_\tau^i z\in U_0\) for any
\(0\le i\le r\). Invariance and area preservation on \(D_\tau\)
bound their area by
\[
 C(r+1)(a_*+s_0/\gamma_0^2)=O(\tau^6).
\]
For the remaining points each step stays on the same side of
\(\partial I\), since \(d(G z_i)\ge ca_*\) and
\(\delta_0\ll a_*\). Inside \(I\) we use
\eqref{b:closeframe} and the positive quadrant for the lower bound,
and \(\|A\|=\Lambda_A\) for the upper bound. The endpoint frames
then give
\[
 |h_r(z)-\chi_A|\le C\big(\tau^{800}+|\log a_*|/r\big).
\]
For the remaining exterior points let \(t_i=|X(z_i)|\).
Here we use \eqref{b:exterior}.

\smallskip
\noindent\emph{Some \(t_i\le s_0\).}
Whenever \(t_i\le2s_0\) we have \(\|DX(z_i)\|\le\gamma_0\).
In flow time \(|u|\le1\) the displacement is at most \(Ct_i\)
by the Lipschitz bound for \(X\), so along that arc
\(\|DX\|\le\gamma_0+Cs_0\). The variational equation and the
comparison with \(G_\tau\) yield
\[
 \|DG(z_i)\|\le1+C\gamma_0,\qquad
 t_{i\pm1}\le(1+C\gamma_0)t_i+C\delta_0
\]
for indices in the block. In the backward estimate use
\(|G^{-1}z_i-z_{i-1}|\le\operatorname{Lip}(G^{-1})\delta_0\).
Iterate in both directions from the small value. Since
\(r\gamma_0=o(1)\) and \(r\delta_0=o(s_0)\), a first crossing
of \(2s_0\) is impossible. Thus \(h_r\le C\gamma_0\).

\smallskip
\noindent\emph{Every \(t_i>s_0\).}
At each station use the positively oriented orthonormal basis
with first vector \(X(z_i)/t_i\). Let \(A_i\) represent
\(DG_\tau(z_i)\) between consecutive bases. Its first column is
\((t_{i+1}/t_i,0)^{\mathsf T}+O(\delta_0/s_0)\) by
\eqref{b:exterior} and \eqref{b:return}. As
\(\|A_i^{\pm1}\|\le C\), the ratios \(t_{i+1}/t_i\) are bounded
above and away from zero. Set \(b_i=(A_i)_{12}\) and solve for
the last entry using the determinant. Then
\[
 A_i=T_i+O(\delta_0/s_0),\qquad
 T_i=\begin{pmatrix}t_{i+1}/t_i&b_i\\0&t_i/t_{i+1}\end{pmatrix}.
\]
The upper right entry of \(T_{j-1}\cdots T_i\) equals
\[
 t_i t_j\sum_{l=i}^{j-1}\frac{b_l}{t_l t_{l+1}} .
\]
The diagonal entries telescope. Consequently the norms of all
subproducts, including the empty product, are bounded by
\(L=C(1+r)s_0^{-2}=O(\tau^{-44})\). Expand each difference of
products with a true prefix, a single error and a triangular
suffix. If \(M\) is the maximum norm of a true prefix, then
\[
 M\le L+CrL(\delta_0/s_0)M .
\]
The coefficient of \(M\) on the right is \(O(\tau^{1932})\).
Hence \(M\le2L\), giving \(h_r\le C\tau^4|\log\tau|\).
Combining the two exterior estimates with the interior estimate
and using \(h_r\le C\) on the discarded points proves
\begin{equation}\label{b:short}
 \int_{D_\tau}|h_r-\chi_A{\bf1}_I|\,dz\le C\tau^4|\log\tau|.
\end{equation}

\subsection{Matching estimates on the same base}
Let \(B\subset D_\tau\) be measurable and invariant modulo zero
under \(G_\tau\). Divide \(n_*\) into blocks of length \(r\) and
a remainder. Subadditivity and the identical integrals on \(B\)
for each full block give
\[
 \int_B h_{n_*}\,dz\le\int_B h_r\,dz+C r/n_*,
 \qquad r/n_*=O(\tau^{492}).
\]
Put \(\widehat h(z)=n_*^{-1}\log\|DF^T(\mathcal Qz)\|\).
Changing coordinates only at the two endpoints yields
\[
 |\widehat h-h_{n_*}|\le C(1+|\log\ell|)/n_*\le C\tau^{494},
 \qquad
 \frac pJ H_T(\mathcal Q B)=\int_B\widehat h\,dz .
\]
Using \eqref{b:short} above and integrating \eqref{b:pointwise}
over \(B\cap I_\tau^+\) below, we obtain
\begin{equation}\label{b:launch}
 -C\tau^{102}\le
 \frac pJ H_T(\mathcal Q B)-\chi_A|B\cap I|
 \le C\tau^4|\log\tau|.
\end{equation}
In particular \(B=D_\tau\) gives both bounds on \(E\). The
negative part of \(\widehat h-\chi_A{\bf1}_I\) has integral at
most \(C\tau^{102}\) by the pointwise bound and the area removed
from \(I\). Thus the integral of \(|\widehat h-\chi_A{\bf1}_I|\) is at
most \(C\tau^4|\log\tau|\). These finite-time estimates hold
for every accepted field and every enclosing disc supplied by
Section~\ref{b:curve}, without requiring \(G_\tau I=I\).

\section{The balance of expansion and loss}\label{b:balance}

\subsection{An identity before choosing the field}
Fix any accepted field and any of the discs in \eqref{b:tower}.
For \(Q=2^jT\), \(j\ge0\), we have \(F^QE=E\). Changing
variables in the second half of the window gives
\begin{equation}\label{b:telescope}
 H_Q(E)-H_{2Q}(E)=\frac1{2Q}\int_E D_Q\,dz .
\end{equation}
Define the sum of the deep losses on this base by
\[
 Z_E=\sum_{j\ge0,\ Q=2^jT}\frac1{2Q}
             \int_E D_Q\,{\bf1}_{\{D_Q\ge Q^{0.99}\}}\,dz .
\]
All terms in \eqref{b:telescope} on the right are nonnegative.
The complementary losses with \(D_Q<Q^{0.99}\) cost in total
at most
\[
 \frac{|E|}{2}\sum_{j\ge0}(2^jT)^{-0.01}
      \le C J T^{-0.01}\le C J\tau^5 .
\]
Here the small area of the base is essential.

For fixed \(\tau\) the multiplicative ergodic theorem \cite{Ose}
on the invariant disc gives almost everywhere convergence of
\(Q^{-1}\log\|DF^Q(z)\|\) to the largest exponent
\(\lambda_+(F,z)\) per physical iterate. The one-step logarithmic
norm is bounded, as is its inverse counterpart. Bounded convergence
and telescoping give
\[
 0\le H_T(E)-\int_E\lambda_+(F,z)\,dz-Z_E\le C J\tau^5 .
\]
In particular the series converges for each such base. By
disjointness and orbit invariance of the exponent,
\(\int_{\mathcal T}\lambda_+\,dz=p\int_E\lambda_+\,dz\).
Insert \eqref{b:launch} with \(B=D_\tau\) and use
\(p\tau^5\le C\tau^{31/16}\). We arrive at the deterministic
balance
\begin{equation}\label{b:identity}
 \left|\frac1J\int_{\mathcal T}\lambda_+(F,z)\,dz+
        \frac pJ Z_E-|I|\chi_A\right|\le C\tau^{31/16}.
\end{equation}
The matching upper estimate is needed for the two-sided balance.
For positivity alone, the lower estimate \eqref{b:lower} and the
same telescoping argument already give
\[
 \frac1J\int_{\mathcal T}\lambda_+\,dz
 \ge |I|\chi_A-C(\tau^{102}+p\tau^5)-\frac pJ Z_E .
\]
Both estimates allow the entire leading term to be lost. It
suffices to have \(pZ_E/J\le |I|\chi_A-\kappa\) on one base,
with fixed \(\kappa>0\). We now apply Theorem~\ref{thm:window}
to select a field with this property.

\subsection{Applying the estimate on the invariant interior}
For the map \eqref{b:field} we use \(E_F=K_F\) at every scale
\(Q\ge T\). This set is
invariant and depends only on the map. The graph of \(K_F\) is
jointly measurable, since the forward and inverse solutions of
\eqref{w:gen} depend continuously on the field in the chosen norm
and can also be read by contraction iteration. The countable
intersection defining \(K_F\) thus uses measurable maps.

In the notation of Section~\ref{sec:window} we have
\[
 P_0=f_0,\qquad W_0=\omega\ell b^{[M_c]},\qquad
 \lambda=c_\rho\ell^2,\qquad \nu_j=e^{-3\rho'|j|_1}.
\]
The positive spectrum satisfies \eqref{w:spectrum}, and
\[
 \log^+(1/\lambda)\le C_\rho(1+\tau k)
        \le C_\rho\tau^{-2}\le C_\rho Q^{1/250}.
\]
The same acceptance event works for all these \(Q\). The constant
mode, the unit ball in standard coordinates, convergence, and the
bounds on the double ball were included in \eqref{b:field} and
its construction.

To check the full coordinate domain, write
\(L_W(u,P)=(u+W_P(u,P),P)\). The mixed coordinates are
\(y_F=L_W^{-1}\), and \(x_F=x\circ L_W^{-1}\) uses the sines of
Section~\ref{sec:window}. Take
\[
 B_x=[-\sin(3\sigma),\sin(3\sigma)]^2 .
\]
The maps \(L_W^{\pm1}\) and \(F^{\pm1}\) are uniformly close to
the identity with fixed complex margins. The physical stations
in \(K_F\) therefore have \(x_F\)-images strictly inside \(B_x\)
with uniform room. The principal inverse sine takes the whole
square back to \([-3,3]^2\) in mixed coordinates. Successive
applications of \(L_W,F,L_W^{-1}\) stay in \([-4,4]^2\).
As \(\sigma<\pi/40\), the sine change is uniformly bi-Lipschitz
there. This gives \eqref{w:lip} on the physical region and on
all of \(B_x\) for the conjugated map. The same compositions
are holomorphic with uniformly bounded values and derivatives
on fixed smaller complex neighbourhoods of these bounded sets.
Thus the polynomial bounds in \(Q\) hold also at every auxiliary
centre in the square.

For \(z\in K_F\) the closeness of \(L_W^{-1}\) to the identity
gives
\[
 |y_F(z)|\le 2/3,\qquad
 \omega(y_F(z))\ge (5/9)^2 e^{-4/9}.
\]
Thus the exceptional set in \eqref{w:S1} is empty for all
sufficiently large \(Q\).

All these bounds are uniform for sufficiently small \(\tau\) and
all \(Q\ge T\). In particular the threshold in
Theorem~\ref{thm:window} is independent of \(\tau\). Since
\(T\ge\tau^{-500}\to\infty\) as \(\tau\to0\), taking \(\tau\)
sufficiently small puts every \(Q\ge T\) above that threshold.
Applying \eqref{w:S3} gives
\begin{equation}\label{b:interior}
 \mathbb E_{\mathcal A}
  |\{z\in K_F\mid D_Q\ge Q^{0.99}\}|\le C e^{-cQ^{0.91}} .
\end{equation}
We used the original physical map at all \(2Q\) steps, with the
same deterministic part and field. No return time enters the
coordinate bounds.

\subsection{Field selection and entropy}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Define the measurable nonnegative random variable
\[
 Z_{\rm in}=\sum_{j\ge0,\ Q=2^jT}\frac1{2Q}
       \int_{K_F} D_Q\,{\bf1}_{\{D_Q\ge Q^{0.99}\}}\,dz .
\]
Summing \eqref{w:deep} by monotone convergence under the one
conditional law gives
\[
 \mathbb E_{\mathcal A} Z_{\rm in}
 \le C\sum_{j\ge0}\exp(-c(2^jT)^{0.91})
 \le C e^{-c' T^{0.91}}\le C e^{-c''\tau^{-455}} .
\]
Since \(J=\tau^{2+\alpha/2}e^{-\tau k}\),
\(\tau k=O(\tau^{-2})\) and \(p\le C\tau^{-49/16}\),
Markov's inequality yields
\[
 \Pr_{\mathcal A}\{Z_{\rm in}>\tau^2J/p\}
 \le\frac{p}{\tau^2J}\,\mathbb E_{\mathcal A}Z_{\rm in}
 \le C e^{-c\tau^{-455}}.
\]
Choose a field with \(Z_{\rm in}\le\tau^2J/p\), then take any
of its enclosing discs. For this field \(Z_E\le Z_{\rm in}\)
because \(E\subset\mathcal T\subset K_F\). This is a pointwise
comparison, so taking expectations required no measurable choice
of enclosing curve. The balance \eqref{b:identity} now gives
\begin{equation}\label{b:positive}
 \int_{\mathcal T}\lambda_+(F,z)\,dz
 \ge J\big(|I|\chi_A-C\tau^{31/16}\big).
\end{equation}

For the entropy formula extend the real map smoothly to a large
flat torus. Cut off the Hamiltonian \eqref{b:ham} and the full
generating perturbation \(W\) of \eqref{b:field} separately in a
large period cell. Use fixed smooth cutoffs equal to one on
neighbourhoods of the disc, its intervening flow arcs and the
mixed coordinates needed in \eqref{w:gen}, vanishing near the
cell boundary. The cut-off generating perturbation still has
small real second derivatives by its \(C^2\) bound. Its periodic
extension gives an invertible area-preserving generating map,
and the cut-off Hamiltonian gives a smooth area-preserving flow.
Their composition agrees with \(F\) near the disc. This extension
serves only to apply the real entropy formula.

The torus is compact without boundary. The extended diffeomorphism
is smooth (in particular, it has a H\"older continuous derivative).
The invariant
probability with density \({\bf1}_{\mathbb D}/\pi\) relative to
unnormalised flat area is absolutely continuous. The resulting
probability system agrees modulo null sets with the disc system
and has the same entropy. For Pesin's entropy formula
\cite[Theorem~5.1]{Pes77} we use the version for absolutely
continuous invariant probabilities given by Ma\~n\'e
\cite[p.~95, (2)]{Mane81} with the errata \cite{Mane83}.
On the disc the exponents are opposite by area preservation, so
\eqref{b:positive} yields
\begin{equation}\label{b:entropy}
 h_\nu(F)=\frac1\pi\int_{\mathbb D}\lambda_+(F,z)\,dz
     \ge \frac J\pi\big(|I|\log(9+4\sqrt5)-C\tau^{31/16}\big).
\end{equation}
Finally,
\(-\log J=\tau k+(2+\alpha/2)|\log\tau|
 \le C_\alpha\tau^{-1-\alpha}\).
Together with \(\tau\asymp_\rho\varepsilon\) and the holomorphic
bounds following \eqref{b:field}, this proves \eqref{b:main}.
\end{proof}

%% file: example.tex
\section{An obstruction at very small amplitudes}\label{sec:counter}

\begin{proposition}\label{x:prop}
For every sufficiently large \(Q\) there is a real analytic
area-preserving plane diffeomorphism \(P_{0,Q}\) such that the
family \(F=S_{\omega\Phi}\circ P_{0,Q}\), with
\[
 d=Q^{0.99},\qquad \lambda=c_\rho e^{-100d},\qquad
 \nu_\mu=e^{-3\rho|\mu|_1},\qquad
 \omega(y)=(1-|y|^2)^2e^{-|y|^2},
\]
satisfies all hypotheses of Theorem~\ref{thm:window} except the
amplitude bound, with uniform constants, fixed period and source
\(\mathbb D\). Every accepted field satisfies
\begin{equation}\label{x:area}
 |\{z_0\in\mathbb D\mid D_Q\ge d\}|\ge cQ^{-4}.
\end{equation}
\end{proposition}

\begin{proof}
We arrange for a sequence of expanding shears to be followed by
their inverses. Rotation carries the points from one prescribed
step to the next, so the same analytic map acts at every time.

\smallskip
\noindent\emph{The expanding part.}
Take \(r=Q^{-2}\), \(\eta=Q^{-5}\), \(a=1-Q^{-6}\) and
\(n=\lceil2d\rceil\le Q\). Put
\[
 f(t)=\pi^{-1}\arg(1+ae^{2\pi\mathrm i t}),\quad
 H(x,y)=(x+\eta f(y/\eta),y),\quad
 V(x,y)=(x,y+\eta f(x/\eta)).
\]
The right half-plane argument gives an odd periodic function of
modulus at most \(1/2\), with periodic primitive \(A\), \(A(0)=0\).
For \({\rm dist}(t,\tfrac12+\mathbb Z)\ge Q^{-2}\),
\[
 1/2\le f'(t)=1-\frac{1-a^2}{|1+ae^{2\pi\mathrm i t}|^2}\le1 ,
\]
since the denominator is at least \(cQ^{-4}\). On the strip
\(|\Im t|\le c Q^{-6}\), both \(1+ae^{\pm2\pi\mathrm i t}\)
stay in the right half-plane with moduli at least \(c'Q^{-6}\).
The difference of their logarithms divided by \(2\pi\mathrm i\)
extends \(f\) with bound \(O(\log Q)\). Vertical integration
gives a uniform bound for \(A\).

Let \(T=V\circ H\). Take the complete \(\eta\)-period squares
in \([-r/10,r/10]^2\), of total area at least \(cr^2\).
Each shear preserves area on the torus of period \(\eta\).
Excluding the bad phases at all \(2n\) shears of \(T^n\)
thus removes a fraction at most \(4n/Q^2\) from each square.
On the remaining set \(G\), \(|G|\ge cQ^{-4}\), each pair of
shears increases the smaller component of a positive tangent
vector by a factor at least \(3/2\). Applying this to \((1,1)\)
gives \(\|DT^n\|\ge(3/2)^n\). Each forward step and each inverse
step retracing the orbit has derivative norm at most \(4\).
The intermediate displacements are at most \(2n\eta=o(r)\).

\smallskip
\noindent\emph{Realising the steps.}
Let \(R\) be rotation through \(\pi/Q\), \(c_0=(1/2,0)\),
\(c_j=R^jc_0\) and \(Z_j(z)=R^j(c_0+z)\). The first \(2Q\)
centres have pairwise distances at least \(1/Q\). For
\(0\le j<2Q\) prescribe the local comparison map
\[
 G_j=Z_{j+1}T^{s_j}Z_j^{-1},\qquad
 s_j={\bf1}_{[Q-n,Q)}(j)-{\bf1}_{[Q,Q+n)}(j).
\]
The ideal orbit from \(Z_0(G)\) stays within \(r/5\) of \(c_j\).
Its first \(Q\) steps give \(T^n\) in the rotating coordinates
and its full product is the identity.

In the coordinates of each active centre use \eqref{w:gen} with
\(N=Q^2\) and
\begin{align*}
 b(u,P)&=\exp\big(-((u^2+P^2)/r^2)^N\big),\\
 m(u,P)&=1-\exp\big(-Q^2(1-(1/2+u)^2-P^2)^2\big),\qquad \chi=bm,\\
 W_H^s&=s\eta^2 A(P/\eta)\chi,\qquad
 W_V^s=-s\eta^2 A(u/\eta)\chi,\qquad s=\pm1 .
\end{align*}
With \(\chi=1\) these would give \(H^s,V^s\). The factor \(m\)
and its gradient vanish on the physical circle in these coordinates,
so the conjugated maps fix that circle pointwise.
On the real plane the first two derivatives of \(b\) are bounded
by \(CN/r,C(N/r)^2\) by radial differentiation, and those of \(m\)
by \(CQ^2,CQ^4\). Thus for either generating function
\[
 \|\nabla W\|_\infty\le C(\eta+\eta^2 Q^4)\le C\eta,\qquad
 \|W_{uP}\|_\infty\le C(\eta Q^4+\eta^2Q^8)=O(Q^{-1}).
\]
The mixed derivative involves only \(f\), since the primitive
uses a single coordinate. The implicit equations in both
directions are globally solvable by monotonicity and bounded
displacement. Each factor is analytic and area preserving.

We detail the complex bounds to ensure uniformity in \(Q\).
Over a fixed bounded real region take imaginary parts at most
\(Q^{-16}\). At real radius at least \(r/2\) the argument of
\(u^2+P^2\) is \(O(Q^{-16}/r)\), still \(o(1)\) after multiplication
by \(N\). At smaller radii the base of the power has modulus
below \(1/2\). Hence \(b\) is bounded, as is \(m\), and
\(Q^{-16}/\eta\ll Q^{-6}\) allows the strip bound for \(A\).
In this complex region \(\chi=1+O(e^{-cQ^2})\) for real radius
at most \(3r/5\), and \(\chi=O(e^{-cQ^2})\) for radius at least
\(3r/2\). Cauchy estimates give polynomial bounds for every
fixed derivative, preserving exponentially small errors on
slightly smaller regions.

At each real solution the bound on \(W_{uP}\) persists with
modulus below \(1/2\) on a polydisc of inverse polynomial radius,
by the third derivative bound. Shrinking the input radius by
a further polynomial factor makes the displacement of the centre
in the implicit equation less than half the solution radius.
Contraction gives holomorphic forward and inverse maps. Since
real mixed and input coordinates differ by \(O(\eta)\), the same
contraction estimate on the residual, followed by Cauchy estimates,
gives \(C^2\) error at most \(e^{-cQ^2}\) relative to the shear
within \(r/3\) of the centre and to the identity outside \(3r\).
The latter comparison holds also in \(C^1\) on smaller complex
polydiscs of inverse polynomial radius.

Apply the pairs \(S_{W_V^+}S_{W_H^+}\) or
\(S_{W_H^-}S_{W_V^-}\) according to the sign of \(s_j\),
conjugated by \(Z_j\), in increasing order of active centres.
Finish with \(R\) to obtain \(P_{0,Q}\). The total real displacement
before \(R\) is \(O(Q\eta)=o(r)\). At most one centre is within
\(5r\) of any initial point, so at most two factors require a
polynomial derivative bound. All others act outside \(3r\).
Choose \(C_0\) so that each factor has derivative bound \(Q^{C_0}\)
on polydiscs of radius \(Q^{-C_0}\). An input perturbation of
size \(Q^{-4C_0}\) stays within
\[
 C Q^{-4C_0}Q^{2C_0}(1+e^{-cQ^2})^{4n}\ll Q^{-C_0}
\]
throughout. The same argument in reverse applies to the inverse.
On \(B(c_j,r/4)\), the accumulated errors from the distant
factors pass through at most two local factors with polynomially
bounded second derivatives. As \(Q\eta=o(r)\), we conclude
\begin{equation}\label{x:local}
 \|P_{0,Q}-G_j\|_{C^1(B(c_j,r/4))}\le e^{-cQ^2}
\end{equation}
after decreasing \(c\), including at inactive centres.

\smallskip
\noindent\emph{The perturbed product.}
Use the full Fourier basis and take
\(\mathcal A=\{\|\Phi\|_*\le e^{-100d}\}\), where the norm
is the maximum of the sup norms through order two on the strip
\(\sigma|\Im y_m|\le\rho\), \(m=1,2\).
The expected absolute Fourier sum with these derivative weights
is at most \(C_\rho\lambda\). The same bound for each unit
direction follows by Cauchy--Schwarz. Thus a small fixed \(c_\rho\)
gives both acceptance conditions. On the doubled ball the
Hessian of \(\omega\Phi\) has entries below \(1/8\) in modulus,
and the generating map fixes the circle. It differs from the
identity in \(C^2\) by \(O(e^{-100d})\) on bounded real regions
and has a fixed complex margin. Hence the disc is invariant and
\eqref{w:S1} holds. A fixed small \(\sigma\) provides a single
chart with a buffered square containing the disc image, since
the physical map is a rotation up to \(O(Q\eta)\). The bounds
just proved for both directions on enlarged real regions and
their complex neighbourhoods give \eqref{w:lip} and the required
extensions in both coordinate systems.

By \eqref{x:local} the \(C^1\) error of \(F\) relative to \(G_j\)
on \(B(c_j,r/4)\) is at most \(e^{-98d}\).
Write \(z_j,\bar z_j\) for the true and ideal orbits from the
same point of \(Z_0(G)\). While their difference is at most
\(e^{-90d}\), the bound on the ideal derivative and the polynomial
second derivative bound give \(\|DG_j\|\le 5^{|s_j|}\) on the
joining segment. Thus, inductively,
\[
 \max_{j\le2Q}|z_j-\bar z_j|\le 2Q\,5^{2n}e^{-98d}<e^{-90d}.
\]
The derivative errors per step are below \(e^{-88d}\).
Each consecutive product has norm at most \(2\cdot5^{2n}\)
since at inactive steps the true norm is at most \(1+e^{-98d}\).
Telescoping gives error at most \(8Q\,5^{4n}e^{-88d}<e^{-70d}\)
for every prefix product. Consequently
\[
 D_Q\ge 2X(0,Q)-2X(0,2Q)
       \ge (4\log(3/2)-o(1))d>d .
\]
The area of \(Z_0(G)\) proves \eqref{x:area}.
\end{proof}

The deterministic centre here varies with the scale. The example
rules out a uniform estimate allowing arbitrary amplitudes with
this fixed spectral shape. It leaves open the optimal exponent
in \eqref{w:spectrum}.